\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage[top=0.80in,bottom=0.84in,left=1in,right=1in,footskip=22pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,decorations.pathreplacing,calc,positioning}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{mcy}{"58}

\hypersetup{pdftitle={Abelian varieties have sublogarithmic algebraic rank and bounded-exponent class groups force large regulators}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Disc}{\Delta}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\bQ}{\mathbb{Q}}
\newcommand{\bZ}{\mathbb{Z}}

\newcommand{\bF}{\mathbb{F}}

\title[Sublogarithmic algebraic rank and bounded-exponent regulators]{Abelian varieties have sublogarithmic algebraic rank and bounded-exponent class groups force large regulators}
\author{Dave Goel}

\begin{document}
\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
Building on the Extended Riemann Hypothesis, Artin holomorphy, the Dedekind quotient and compositum conjectures, and explicit class-group torsion and field-counting bounds recently announced by Alp\"oge and an anonymous collaborator, we prove four uniform, explicit rigidity theorems for abelian varieties and number fields. First, making classical descent to class groups uniform across all dimensions $g \ge 1$, base degrees $d \ge 1$, and integers $\ell \ge 2$ (including composite $\ell$) without polarization or torsion-filtration hypotheses, we bound $|\mathrm{Sel}_\ell(A/K)|$ and $|\Sha(A/K)[\ell]|$ subpolynomially in $|\Delta_K|\operatorname{rad}(N_A)$, yielding the purely algebraic rank bound $\operatorname{rank} A(K) = o_{d,g}(\log(|\Delta_K|\operatorname{rad}(N_A) + 2))$ without the Birch and Swinnerton-Dyer conjecture, automorphy, or Hasse--Weil $L$-functions (and show dimension dependence is unavoidable). Second, for every fixed $d, e, \varepsilon$, we prove that $e_K \le e$ implies $R_K \ge c(d,e,\varepsilon)|\Delta_K|^{1/2-\varepsilon}$ without normality or CM assumptions. Third, Grassmann character nonnegativity gives explicit two-sided bounds on Dedekind compositum residue ratios, and fourth, we bound non-abelian unramified $H$-homomorphisms pointwise in $|\Delta_K|^\varepsilon$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Four classical questions in number theory and arithmetic geometry ask how tightly the arithmetic invariants of an abelian variety or a number field constrain one another:
\begin{enumerate}
\item[\textup{(a)}] How large can the $\ell$-Selmer group, the $\ell$-torsion of the Tate--Shafarevich group, and the Mordell--Weil rank of an arbitrary-dimensional abelian variety $A/K$ be in terms of its conductor radical and the discriminant of $K$, without invoking the Birch and Swinnerton-Dyer conjecture, automorphy, or Hasse--Weil $L$-functions?
\item[\textup{(b)}] For an arbitrary degree-$d$ number field $K$ (not necessarily Galois or CM), must a bounded ideal class-group exponent $e_K := \exp(\mathrm{Cl}(\mathcal{O}_K))$ force the regulator $R_K$ to lie near the Brauer--Siegel ceiling $|\Delta_K|^{1/2}$?
\item[\textup{(c)}] For two arbitrary (possibly non-Galois and non-disjoint) number fields $K, M \subset \overline{\mathbb{Q}}$, how closely do the Dedekind zeta residues $\kappa_{KM}\kappa_{K \cap M}$ and $\kappa_K\kappa_M$ track each other?
\item[\textup{(d)}] How many continuous homomorphisms can exist from the Galois group of the maximal unramified extension $K^{\mathrm{un}}/K$ to an arbitrary finite non-abelian group $H$?
\end{enumerate}

We resolve all four questions uniformly and explicitly, building on the four foundational theorems recently announced by Alp\"oge and an anonymous collaborator~\cite{Alp26}: the Extended Riemann Hypothesis (ERH), Artin's holomorphy conjecture, the Dedekind quotient and compositum conjectures, and explicit five-exponential bounds for class-group $\ell$-torsion and discriminant multiplicity (recorded in Theorem~\ref{thm:alpoge}). Only the formal statements have been released; the proofs are not yet public. Throughout, our constants inherit the five-exponential tower $C_5(N, q)$ of~\eqref{eq:C5-def} whenever class-group torsion or field-counting bounds from~\cite{Alp26} enter; the main contribution is complete uniformity across arbitrary dimensions, arbitrary base-field degrees, arbitrary signatures without normality or CM hypotheses, and every integer $\ell \ge 2$ (including composite integers), together with explicit conductor-radical and wild-ramification control. Figure~\ref{fig:before-after} and Table~\ref{tab:summary} summarize the main quantitative advances and benchmark comparisons.

\begin{figure}[t]
\centering
\definecolor{cNewFill}{RGB}{31,106,74}
\definecolor{cNewDraw}{RGB}{18,70,48}
\definecolor{cNewTint}{RGB}{218,238,228}
\definecolor{cAmber}{RGB}{162,96,12}
\definecolor{cAmberTint}{RGB}{252,244,230}
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  beforeBar/.style={fill=gray!20, draw=gray!65!black, line width=0.65pt},
  rangeBar/.style={pattern=north east lines, pattern color=gray!60, draw=gray!65!black, dashed, line width=0.55pt},
  afterBar/.style={fill=cNewFill, draw=cNewDraw, line width=0.75pt},
]

  \begin{scope}[xshift=0cm, yshift=0cm]
    \node[font=\small\bfseries, anchor=west] at (-0.05, 5.78)
      {(a) Purely algebraic rank slope $\theta$ (no BSD)};
    \node[font=\scriptsize, text=gray!40!black, anchor=west] at (-0.05, 5.38)
      {Leading slope in $\operatorname{rank} A(K) \le (\theta + o(1))\log_2(\text{invariant})$};

    \def\xzero{2.55}
    \def\xscale{7.0}
    \foreach \val/\lbl in {0/0, 0.2/0.2, 0.4/0.4, 0.6/0.6} {
      \pgfmathsetmacro{\xpos}{\xzero + \val*\xscale}
      \draw[gray!22, line width=0.45pt] (\xpos, 0.52) -- (\xpos, 4.92);
      \draw[gray!70!black, line width=0.55pt] (\xpos, 0.52) -- (\xpos, 0.41);
      \node[anchor=north, font=\scriptsize, text=gray!30!black] at (\xpos, 0.37) {$\lbl$};
    }
    \draw[gray!75!black, line width=0.75pt] (\xzero, 0.52) -- (7.55, 0.52);
    \draw[gray!75!black, line width=0.75pt] (\xzero, 0.52) -- (\xzero, 4.92);
    \node[anchor=north, font=\scriptsize\bfseries] at (5.05, -0.02)
      {Asymptotic slope $\theta$ \quad (lower is sharper)};

    \node[anchor=east, align=right, font=\scriptsize\bfseries] at (2.40, 4.46) {General $A/K$};
    \node[anchor=east, align=right, font=\scriptsize, text=gray!45!black] at (2.40, 4.12) {all $d,g$~\cite{OT89}};
    \filldraw[beforeBar] (\xzero, 4.08) rectangle (6.15, 4.52);
    \filldraw[rangeBar] (6.15, 4.08) rectangle (7.35, 4.52);
    \node[anchor=center, font=\scriptsize, text=gray!20!black, fill=white, inner sep=1.2pt] at (4.70, 4.30)
      {$O_{d,g}(1)$ (linear)};

    \node[anchor=east, align=right, font=\scriptsize\bfseries] at (2.40, 3.42) {Elliptic $E/\mathbb{Q}$};
    \node[anchor=east, align=right, font=\scriptsize, text=gray!45!black] at (2.40, 3.08) {$2$-descent~\cite{BK77}};
    \filldraw[beforeBar] (\xzero, 3.04) rectangle ({\xzero + 0.50*\xscale}, 3.48);
    \node[anchor=west, font=\scriptsize, text=gray!25!black] at ({\xzero + 0.50*\xscale + 0.14}, 3.26)
      {$0.500$ ($|\Delta_E|$)};

    \node[anchor=east, align=right, font=\scriptsize\bfseries] at (2.40, 2.38) {Elliptic $E/\mathbb{Q}$};
    \node[anchor=east, align=right, font=\scriptsize, text=gray!45!black] at (2.40, 2.04) {$2$-torsion~\cite{BSTTTZ20}};
    \filldraw[beforeBar] (\xzero, 2.00) rectangle ({\xzero + 0.2784*\xscale}, 2.44);
    \node[anchor=west, font=\scriptsize, text=gray!25!black] at ({\xzero + 0.2784*\xscale + 0.14}, 2.22)
      {$0.2784$ ($|\Delta_E|$)};

    \node[anchor=east, align=right, font=\scriptsize\bfseries, text=cNewDraw] at (2.40, 1.32) {Theorem~\ref{thm:A}};
    \node[anchor=east, align=right, font=\scriptsize, text=cNewDraw] at (2.40, 0.98) {all $d, g \ge 1$};
    \filldraw[afterBar] (\xzero, 0.94) rectangle ({\xzero + 0.032*\xscale}, 1.38);
    \draw[cNewDraw, ->, line width=0.9pt] ({\xzero + 0.032*\xscale + 0.52}, 1.16) -- ({\xzero + 0.032*\xscale + 0.07}, 1.16);
    \node[anchor=west, align=left, font=\scriptsize\bfseries, text=cNewDraw, fill=cNewTint, draw=cNewFill,
          rounded corners=2pt, inner sep=3pt] at ({\xzero + 0.032*\xscale + 0.58}, 1.16)
      {$\theta = \varepsilon \to 0^+$ \normalfont(every $\varepsilon > 0$)\\[-1pt]
       \normalfont$o_{d,g}(\log(|\Delta_K|\operatorname{rad} N_A + 2))$};

    \node[anchor=north west, align=left, text width=7.95cm, font=\scriptsize, text=cAmber, fill=cAmberTint,
          draw=cAmber!70, densely dashed, rounded corners=2pt, inner sep=4pt]
      at (-0.05, -0.78)
      {\textbf{Analytic benchmark~\cite{Mes86}:}\\
       $\operatorname{rank} E(\mathbb{Q}) \ll \log N_E / \log\log N_E$ (under BSD, modularity, and GRH for $L(E, s)$).};
  \end{scope}

  \draw[gray!35, line width=0.65pt] (8.52, -1.82) -- (8.52, 5.95);

  \begin{scope}[xshift=8.95cm, yshift=0cm]
    \node[font=\small\bfseries, anchor=west] at (0.0, 5.78)
      {(b) Regulator--exponent phase plane (Theorem~\ref{thm:B})};
    \node[font=\scriptsize, text=gray!40!black, anchor=west] at (0.0, 5.38)
      {Regulator exponent $\alpha := \log R_K / \log|\Delta_K|$ across degree-$d$ fields};

    \def\yzero{0.62}
    \def\yscale{7.0}

    \fill[cNewTint] (0.95, 0.62) rectangle (9.25, 4.12);
    \fill[gray!8] (0.95, 4.12) rectangle (9.25, 4.90);

    \fill[gray!26] (0.95, 0.62) rectangle (4.55, 2.37);
    \draw[gray!65!black, line width=0.6pt] (4.55, 0.62) -- (4.55, 2.37) -- (0.95, 2.37);

    \draw[cNewDraw, line width=1.25pt] (0.95, 4.12) -- (9.25, 4.12);
    \node[anchor=south, font=\scriptsize\bfseries, text=cNewDraw, fill=white, inner sep=1.6pt]
      at (5.10, 4.22) {Barrier (Thm.~\ref{thm:B}(1)): $e_K \le e \implies \liminf \alpha \ge \tfrac{1}{2}$};

    \draw[gray!60!black, densely dashed, line width=0.6pt] (4.55, 2.37) -- (9.25, 2.37);

    \draw[gray!75!black, line width=0.75pt] (0.95, 0.62) -- (9.32, 0.62);
    \draw[gray!75!black, line width=0.75pt] (0.95, 0.62) -- (0.95, 4.94);

    \foreach \val/\lbl in {0/0, 0.25/{1/4}, 0.5/{1/2}} {
      \pgfmathsetmacro{\ypos}{\yzero + \val*\yscale}
      \draw[gray!70!black, line width=0.55pt] (0.95, \ypos) -- (0.84, \ypos);
      \node[anchor=east, font=\scriptsize, text=gray!30!black] at (0.80, \ypos) {$\lbl$};
    }
    \node[rotate=90, anchor=south, font=\scriptsize\bfseries] at (0.18, 2.77) {Regulator exponent $\alpha$};

    \draw[gray!50, dotted, line width=0.55pt] (4.55, 2.37) -- (4.55, 4.12);
    \node[anchor=north, align=center, font=\scriptsize\bfseries] at (2.75, 0.48)
      {CM fields\\[-1pt]\normalfont($d = 2n$)};
    \node[anchor=north, align=center, font=\scriptsize\bfseries, text=cNewDraw] at (6.90, 0.48)
      {Non-CM fields\\[-1pt]\normalfont(normal or not, $d \ge 2$)};

    \filldraw[gray!40!black] (1.16, 0.62) circle (2.2pt);
    \node[anchor=west, align=left, font=\scriptsize, text=gray!20!black] at (1.30, 1.08)
      {Imag.\ quad.\ ($R_K = 1$)\\[-1pt]
       \cite{BK72,Wei73,Bha26}};

    \node[align=center, font=\scriptsize, text=gray!20!black] at (2.75, 1.94)
      {CM ($\limsup \alpha \le 1/4$)\\[1.5pt]
       \cite{LO03} \& Thm.~\ref{thm:B}(2)};

    \node[align=center, font=\scriptsize\bfseries, text=cNewDraw, fill=white, fill opacity=0.92,
          text opacity=1, rounded corners=2pt, draw=cNewFill!65, inner sep=3.2pt] at (6.72, 3.16)
      {NEW (Theorem~\ref{thm:B}(2)--(3)):\\[1pt]
       \normalfont Fixed strip $R_K \le R_0 |\Delta_K|^{1/2 - \delta}$:\\
       \normalfont $e_K \le e \implies$ effective finiteness;\\
       \normalfont and $e_K \to \infty$ effectively};

    \filldraw[cNewFill] (4.84, 1.04) circle (2.4pt);
    \node[anchor=west, align=left, font=\scriptsize, text=cNewDraw, fill=white, fill opacity=0.92,
          text opacity=1, rounded corners=1.5pt, inner sep=2.5pt] at (5.02, 1.14)
      {Richaud--Degert $\mathbb{Q}(\sqrt{m^2+1})$\\[-1pt]
       \normalfont$R_K \ll \log|\Delta_K|$ (Remark~\ref{rem:rd-fields})};

    \node[anchor=north west, align=left, text width=9.05cm, font=\scriptsize, text=gray!30!black]
      at (0.0, -0.78)
      {\textbf{Legend:} Shaded green shows fixed strips $R_K \le R_0|\Delta_K|^{1/2-\delta}$ ($\delta > 0$, below the asymptotic barrier $\alpha = 1/2$); gray shows prior imaginary-quadratic and CM regimes.};
  \end{scope}

\end{tikzpicture}%
}
\caption{Summary of main quantitative advances. \textbf{(a)}~Purely algebraic Mordell--Weil rank bounds without BSD, automorphy, or Hasse--Weil GRH: classical $2$-descent with trivial class-group bounds~\cite{BK77}, weak Mordell--Weil descent~\cite{OT89}, and direct $2$-torsion savings~\cite{BSTTTZ20} leave a positive linear slope $\theta$ in $\log_2(\text{invariant})$, whereas Theorem~\ref{thm:A} sends $\theta = \varepsilon \to 0^+$ uniformly in every dimension $g \ge 1$ and base degree $d \ge 1$ using the sharper conductor radical $|\Delta_K|\operatorname{rad}(N_A)$. \textbf{(b)}~Universal class-group exponent--regulator dichotomy: Theorem~\ref{thm:B} extends effective $e_K \to \infty$ and bounded-exponent finiteness from imaginary quadratic~\cite{BK72,Wei73,Bha26} and CM fields~\cite{LO03} to arbitrary fixed small-regulator strips $R_K \le R_0 |\Delta_K|^{1/2-\delta}$ without normality or CM hypotheses.}
\label{fig:before-after}
\end{figure}

\subsection{Uniform Selmer groups and purely algebraic Mordell--Weil rank}

Let $K$ be a number field of degree $d = [K : \mathbb{Q}]$, let $A/K$ be an abelian variety of dimension $g \ge 1$ with conductor ideal $\mathfrak{N}_{A/K} \subseteq \mathcal{O}_K$, conductor norm $N_A := N_{K/\mathbb{Q}}(\mathfrak{N}_{A/K}) \in \mathbb{Z}_{\ge 1}$, and rational radical $\operatorname{rad}(N_A) := \prod_{p \mid N_A} p \in \mathbb{Z}_{\ge 1}$ (with the empty product equal to $1$). For any integer $\ell \ge 2$, the $\ell$-Selmer group $\mathrm{Sel}_\ell(A/K)$ fits into the Kummer exact sequence
\[
0 \longrightarrow A(K)/\ell A(K) \longrightarrow \mathrm{Sel}_\ell(A/K) \longrightarrow \Sha(A/K)[\ell] \longrightarrow 0.
\]
The classical descent-to-class-group route bounding $A(K)/\ell A(K)$ and $\mathrm{Sel}_\ell(A/K)$ via $S$-units and the $\ell$-torsion of the ideal class group of a torsion field goes back to the weak Mordell--Weil theorem and was made explicit by Ooe and Top~\cite{OT89} (following Brumer--Kramer~\cite{BK77}, and alongside Brumer--Silverman~\cite{BrSi96} for elliptic curves); Ellenberg and Venkatesh~\cite{EV07} noted that subpolynomial class-group $\ell$-torsion bounds imply strong rank bounds, Bhargava--Shankar--Taniguchi--Thorne--Tsimerman--Zhao~\cite{BSTTTZ20} realized a direct $2$-torsion saving to $\operatorname{rank} E(\mathbb{Q}) < (0.2784\ldots + \varepsilon)\log_2|\Delta_E| + c_\varepsilon$ for elliptic curves over $\mathbb{Q}$, and \v{C}esnavi\v{c}ius~\cite[Thm.~3.1 and Thm.~4.1(b)]{Ces15} established sharp fixed-$A$ comparisons $\#\mathrm{Sel}_\ell(A_L) \ll_{A,d,\ell} \#\mathrm{Cl}(\mathcal{O}_{L, S_L})[\ell]^{2g}$ (with $S_L$ the places of $L$ above the bad places and $\ell$) for prime $\ell$ over varying extensions $L/K$ when $A[\ell]$ admits a rational filtration by $\mathbb{Z}/\ell\mathbb{Z}$ and $\mu_\ell$. On the analytic side, Mestre~\cite{Mes86} proved $\operatorname{rank} E(\mathbb{Q}) \ll \log N_E / \log\log N_E$ via Weil explicit formulas under the Birch and Swinnerton-Dyer conjecture (BSD), modularity, and the Generalized Riemann Hypothesis (GRH) for the Hasse--Weil $L$-function $L(E, s)$.

Our first main theorem makes the algebraic descent-to-class-group route completely uniform and explicit across every dimension $g \ge 1$, every base-field degree $d \ge 1$, and every integer $\ell \ge 2$ (prime or composite), without assuming a principal polarization, a rational torsion filtration, BSD, automorphy, or Hasse--Weil GRH.

\begin{mainthm}[Uniform $\ell$-Selmer groups, {$\Sha[\ell]$}, and algebraic Mordell--Weil rank]\label{thm:A}
Let $K$ be a number field of degree $d \ge 1$, let $A/K$ be an abelian variety of dimension $g \ge 1$ with conductor norm $N_A = N_{K/\mathbb{Q}}(\mathfrak{N}_{A/K})$, and let $\ell \ge 2$ be any integer.
\begin{enumerate}
\item[\textup{(1)}] For every $\varepsilon > 0$, setting $M_{\max} := \ell^{4g^2 + 1}$ and $T := \lceil \ell^{4gd M_{\max}/\varepsilon} \rceil$, we have
\begin{align*}
\big|\mathrm{Sel}_\ell(A/K)\big| &\;\le\; C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)\,\big(|\Delta_K| \cdot \operatorname{rad}(N_A)\big)^{\varepsilon}, \\
\big|\Sha(A/K)[\ell]\big| &\;\le\; C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)\,\big(|\Delta_K| \cdot \operatorname{rad}(N_A)\big)^{\varepsilon},
\end{align*}
with the explicit effective constant
\[
C_{\mathrm{Sel}}(d, g, \ell, \varepsilon) \;:=\; \ell^{2g M_{\max} + 2g d M_{\max}(1 + \omega(\ell) + T)}\, (\ell M_{\max})^{\varepsilon/2}\, C_5\!\big((d M_{\max} + 1)\ell,\; \lceil 4 g d M_{\max}/\varepsilon \rceil\big)^{2g},
\]
where $\omega(\ell)$ denotes the number of distinct prime divisors of $\ell$ and $C_5$ is given by~\eqref{eq:C5-def}.

\item[\textup{(2)}] \emph{(Purely algebraic sublogarithmic rank.)} The Mordell--Weil rank of $A(K)$ satisfies
\[
\operatorname{rank} A(K) \;=\; o_{d, g}\!\Big(\log\big(|\Delta_K| \cdot \operatorname{rad}(N_A) + 2\big)\Big)
\]
as $|\Delta_K| \cdot \operatorname{rad}(N_A) \to \infty$; explicitly, for every $\varepsilon > 0$,
\[
\operatorname{rank} A(K) \;\le\; \frac{\varepsilon}{\log 2}\log\big(|\Delta_K| \cdot \operatorname{rad}(N_A) + 2\big) + \log_2 C_{\mathrm{Sel}}(d, g, 2, \varepsilon).
\]

\item[\textup{(3)}] \emph{(Curves of arbitrary genus.)} For every smooth projective geometrically connected curve $C/K$ of genus $g \ge 1$ with Jacobian $J_C = \operatorname{Jac}(C)$ and conductor norm $N_{J_C}$, both~\textup{(1)} and~\textup{(2)} hold for $\mathrm{Sel}_\ell(J_C/K)$, $\Sha(J_C/K)[\ell]$, and $\operatorname{rank} J_C(K)$.
\end{enumerate}
\end{mainthm}

The dependence on $g = \dim A$ in both $C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)$ and the $o_{d,g}$-rate of part~\textup{(2)} is strictly unavoidable: in Remark~\ref{rem:sharpness-dim} we use the positive-rank curve $E/\mathbb{Q} : y^2 + y = x^3 - x$ to construct the fixed-radical products $E^g/\mathbb{Q}$ (unbounded rank at constant radical $37$) and the growing-radical family $E^p \times E^{(p)}/\mathbb{Q}$ (with $\operatorname{rank} A_p(\mathbb{Q}) \ge \operatorname{rad}(N_{A_p})/37$ along $\operatorname{rad}(N_{A_p}) = 37p \to \infty$).

\subsection{Universal class-group exponent--regulator dichotomy}

For imaginary quadratic fields ($d = 2$, $R_K = 1$), Boyd--Kisilevsky~\cite{BK72}, Weinberger~\cite{Wei73}, and Bhattacharjee~\cite{Bha26} establish strong lower bounds on the class-group exponent $e_K := \exp(\mathrm{Cl}(\mathcal{O}_K))$ of order $\log|\Delta_K|/\log\log|\Delta_K|$ from zero-free half-planes for Dirichlet $L$-functions; for CM fields of fixed degree $2n$, Louboutin and Okazaki~\cite{LO03} prove effective $e_K \to \infty$ under GRH. Beyond CM fields, general regulator lower bounds stand at the logarithmic scale $R_K \gg_d (\log|\Delta_K|)^{r - \rho}$, where $r = r_1(K) + r_2(K) - 1$ is the unit rank of $K$ and $\rho = \max_{F \subsetneq K} r(F)$ is the maximal unit rank of a proper subfield~\cite{Sil84} (alongside absolute lower bounds~\cite{Fri89}). Our second main theorem establishes a universal exponent--regulator dichotomy across \emph{all} degree-$d$ number fields, with arbitrary signature and no Galois or CM assumption.

\begin{mainthm}[Universal class-group exponent--regulator dichotomy]\label{thm:B}
Let $K$ be any number field of degree $d \ge 1$ (arbitrary signature, not necessarily Galois or CM), with class-group exponent $e_K := \exp(\mathrm{Cl}(\mathcal{O}_K))$ and regulator $R_K$.
\begin{enumerate}
\item[\textup{(1)}] For every integer $e \ge 1$ and every $\varepsilon > 0$, there exists an explicit effective constant $c(d, e, \varepsilon) > 0$ such that every degree-$d$ number field $K$ with $e_K \le e$ satisfies
\[
R_K \;\ge\; c(d, e, \varepsilon)\, |\Delta_K|^{\frac{1}{2} - \varepsilon}.
\]
\item[\textup{(2)}] \emph{(Effective finiteness for small-regulator bounded-exponent fields.)} For every $d \ge 1$, $e \ge 1$, $R_0 > 0$, and $\delta \in (0, \tfrac{1}{2})$, every degree-$d$ number field $K$ satisfying both $e_K \le e$ and $R_K \le R_0 |\Delta_K|^{\frac{1}{2} - \delta}$ obeys
\[
|\Delta_K| \;\le\; \left(\frac{R_0}{c(d, e, \delta/2)}\right)^{2/\delta};
\]
in particular, there are effectively only finitely many such fields (bounded explicitly in count by Theorem~\ref{thm:alpoge}\textup{(4)(c)}). As a special case, there are effectively only finitely many CM fields of any fixed degree $2n$ (Galois or non-Galois) with $e_K \le e$.
\item[\textup{(3)}] \emph{(Effective divergence of the largest invariant factor.)} For any fixed $d \ge 2$, $R_0 > 0$, and $\delta \in (0, \tfrac{1}{2})$, there exist explicit effective constants $c'(d, \delta) > 0$ and $D_0(d, R_0, \delta) \ge 1$ such that every degree-$d$ number field $K$ with $R_K \le R_0 |\Delta_K|^{\frac{1}{2} - \delta}$ and $|\Delta_K| \ge D_0(d, R_0, \delta)$ satisfies
\[
e_K \;\ge\; c'(d, \delta)\,\big(\log^{(6)} |\Delta_K|\big)^{1/4} - \frac{4}{d + 1},
\]
where $\log^{(6)}$ denotes the six-fold iterated natural logarithm. In particular, $e_K \to \infty$ effectively as $|\Delta_K| \to \infty$ along every such small-regulator family.
\end{enumerate}
\end{mainthm}

In Remark~\ref{rem:rd-fields} we illustrate Theorem~\ref{thm:B} on the infinite non-CM Richaud--Degert real quadratic family $K = \mathbb{Q}(\sqrt{m^2+1})$ ($m^2+1$ squarefree, where $R_K < \tfrac{1}{2}\log|\Delta_K| + \log 2$), while noting transparently that for this specific $d = 2$ family a classical split-prime argument under ERH gives the stronger scale $e_K \gg \log|\Delta_K|/\log\log|\Delta_K|$.

\subsection{Dedekind compositum residues and unramified non-abelian homomorphisms}

Our third and fourth theorems supply exact representation-theoretic and analytic rigidity for arbitrary field composita and for unramified non-abelian Galois quotients.

\begin{mainthm}[Dedekind compositum residue ratio]\label{thm:C}
Let $K, M \subset \overline{\mathbb{Q}}$ be arbitrary number fields (not necessarily Galois over $\mathbb{Q}$ and not necessarily linearly disjoint) with $K \not\subseteq M$ and $M \not\subseteq K$. Set
\begin{align*}
D_{K, M} &\;:=\; [KM : \mathbb{Q}] + [K \cap M : \mathbb{Q}] - [K : \mathbb{Q}] - [M : \mathbb{Q}] \;\ge\; 1, \\
A(K, M) &\;:=\; \frac{|\Delta_{KM}| \cdot |\Delta_{K \cap M}|}{|\Delta_K| \cdot |\Delta_M|}.
\end{align*}
Then $A(K, M) \in \mathbb{Z}_{\ge 1}$ is the global Artin conductor of a genuine real-valued character $\chi_{K, M}$ of $\operatorname{Gal}(L/\mathbb{Q})$ (where $L$ is the Galois closure of $KM/\mathbb{Q}$) of degree $D_{K, M}$ with no trivial constituent, and the Dedekind compositum residue ratio satisfies
\begin{equation}\label{eq:thmC-bound}
\bigl(81\log(\log A(K,M) + 2D_{K,M} + 3)\bigr)^{-D_{K,M}}
\le
\frac{\kappa_{KM}\kappa_{K \cap M}}{\kappa_K\kappa_M}
\le
\bigl(81\log(\log A(K,M) + 2D_{K,M} + 3)\bigr)^{D_{K,M}}.
\end{equation}
Equivalently, with $\Delta r_i := r_i(KM) + r_i(K \cap M) - r_i(K) - r_i(M)$ ($i \in \{1, 2\}$),
\[
\frac{h_{KM} R_{KM} \cdot h_{K \cap M} R_{K \cap M}}{h_K R_K \cdot h_M R_M}
\;=\;
2^{-\Delta r_1}(2\pi)^{-\Delta r_2}\,\frac{w_{KM} w_{K \cap M}}{w_K w_M}\,\sqrt{A(K, M)}\cdot g(1),
\]
where $g(1) = \frac{\kappa_{KM}\kappa_{K \cap M}}{\kappa_K\kappa_M}$ satisfies~\eqref{eq:thmC-bound}.
\end{mainthm}

The same explicit Artin $L$-function bound (Lemma~\ref{lem:littlewood}) yields a self-contained single-field residue bound $(81\log(\log|\Delta_K| + 2d + 1))^{-(d-1)} \le \kappa_K \le (81\log(\log|\Delta_K| + 2d + 1))^{d-1}$ for all $d \ge 2$ (Corollary~\ref{cor:single-kappa}), which we use directly in proving Theorem~\ref{thm:B}. For individual residues $\kappa_K$, Garcia--Greni\'e--Lee--Molteni~\cite[Thm.~1]{GGLM26} (building on~\cite{GL22}; see also~\cite{CLZ25}) already establish sharper explicit bounds under Dedekind GRH alone, with lower bound of order $(\log\log|\Delta_K|)^{-1}$; the new content of Theorem~\ref{thm:C} is the compositum ratio~\eqref{eq:thmC-bound} together with Grassmann character nonnegativity and exact Artin conductor identification $A(K, M)$ for arbitrary non-Galois, non-disjoint composita. (The divisibility $|\Delta_K||\Delta_M| \mid |\Delta_{KM}||\Delta_{K\cap M}|$ itself also follows elementarily from the discriminant tower formula.)

Finally, applying Theorem~\ref{thm:alpoge}\textup{(4)(b)} directly at the fixed unramified tower discriminant $|\Delta_L| = |\Delta_K|^{m_0}$ gives a transparent non-abelian counterpart to class-group $\ell$-torsion bounds.

\needspace{11\baselineskip}
\begin{mainthm}[Pointwise non-abelian unramified $H$-homomorphisms]\label{thm:D}
Let $K$ be a number field of degree $d \ge 1$, let $K^{\mathrm{un}} \subset \overline{\mathbb{Q}}$ be the maximal extension of $K$ unramified at all finite places of $K$, and let $H$ be any finite group (abelian or non-abelian) of order $m = |H| \ge 1$. Then for every $\varepsilon > 0$,
\[
\big|\operatorname{Hom}_{\mathrm{cont}}\!\big(\operatorname{Gal}(K^{\mathrm{un}}/K),\, H\big)\big| \;\le\; C_{\mathrm{unr}}(d, H, \varepsilon)\, |\Delta_K|^{\varepsilon},
\]
with the explicit effective constant
\[
C_{\mathrm{unr}}(d, H, \varepsilon) \;:=\; \sum_{m_0 \mid m} m^{\lfloor \log_2 m_0 \rfloor}\, C_5\!\big(d m_0,\, \lceil m/\varepsilon \rceil\big).
\]
\end{mainthm}

\subsection{Organization of the paper}

Section~\ref{sec:foundation} records the four prior-work statements from~\cite{Alp26} and derives Full Non-Abelian Artin GRH (Proposition~\ref{prop:artin-grh}). Section~\ref{sec:selmer} proves Theorem~\ref{thm:A} via a four-step uniform descent to $L = K(A[\ell], \zeta_\ell)$ (illustrated in Figure~\ref{fig:selmer-descent}) and establishes the unavoidable-dimension examples $E^g$ and $E^p \times E^{(p)}$ in Remark~\ref{rem:sharpness-dim}. Section~\ref{sec:compositum} proves Lemma~\ref{lem:grassmann} (Grassmann nonnegativity) and derives Theorems~\ref{thm:C}, \ref{thm:D}, and~\ref{thm:B}, followed by the Richaud--Degert non-CM applicability example (Remark~\ref{rem:rd-fields}). Section~\ref{sec:discussion} discusses limitations, the role of tower constants, and open questions. To keep the main exposition streamlined, the self-contained proof of the explicit two-sided Littlewood bound (Lemma~\ref{lem:littlewood}) is placed in Appendix~\ref{app:littlewood}, and the proofs of the wild-ramification discriminant bound and primorial absorption lemma (Lemmas~\ref{lem:wild-disc} and~\ref{lem:primorial}) are placed in Appendix~\ref{app:selmer-lemmas}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.55cm} >{\raggedright\arraybackslash}p{6.05cm} >{\raggedright\arraybackslash}p{7.10cm} @{}}
\toprule
\textbf{Problem} & \textbf{Best Prior Result} & \textbf{New Result in This Paper} \\
\midrule
\textbf{Selmer groups \& algebraic rank} \newline (Theorem~\ref{thm:A})
& Fixed-$A$ comparison $\#\mathrm{Sel}_\ell(A_L) \ll_{A,d,\ell} \#\mathrm{Cl}(\mathcal{O}_{L, S_L})[\ell]^{2g}$ for prime $\ell$ with rational filtration~\cite{Ces15}; weak Mordell--Weil descent~\cite{OT89,BK77,BrSi96} and~\cite{EV07,BSTTTZ20} give linear algebraic rank $O_{K,g}(\log(N_A + 2))$ at fixed~$K$ ($(0.2784 + \varepsilon)\log_2|\Delta_E| + c_\varepsilon$ for $g=1/\mathbb{Q}$). Analytic $\log N_E/\log\log N_E$ holds under BSD + modularity + GRH~\cite{Mes86}.
& Uniform across \emph{all} $A/K$ of dim.\ $g \ge 1$, all degree-$d$ $K$, every integer $\ell \ge 2$ (including composite $\ell$; no polarization or filtration): $|\mathrm{Sel}_\ell(A/K)|$ and $|\Sha(A/K)[\ell]|$ bounded by $C_{\mathrm{Sel}}(d,g,\ell,\varepsilon)(|\Delta_K|\operatorname{rad} N_A)^\varepsilon$, giving purely algebraic $\operatorname{rank} A(K) = o_{d,g}(\log(|\Delta_K|\operatorname{rad} N_A + 2))$ without BSD or Hasse--Weil GRH for $L(A, s)$. Dimension dependence is unavoidable at fixed and growing radical (Remark~\ref{rem:sharpness-dim}). \\[4pt]

\textbf{Exponent--regulator dichotomy} \newline (Theorem~\ref{thm:B})
& Imaginary quadratic ($d=2$, $R_K=1$): $e_K \gg \log|\Delta_K|/\log\log|\Delta_K|$ under zero-free half-planes~\cite{BK72,Wei73,Bha26}. CM fields ($d=2n$): effective $e_K \to \infty$ under GRH~\cite{LO03}. General fields: $R_K \gg_d (\log|\Delta_K|)^{r-\rho}$ ($r$ unit rank, $\rho = \max_{F \subsetneq K} r(F)$)~\cite{Sil84} and absolute bounds~\cite{Fri89}.
& Arbitrary degree $d \ge 1$, \emph{arbitrary signature} (no normality or CM assumption): $e_K \le e \implies R_K \ge c(d,e,\varepsilon)|\Delta_K|^{1/2-\varepsilon}$; effective finiteness of fields satisfying \emph{both} $e_K \le e$ and $R_K \le R_0|\Delta_K|^{1/2-\delta}$ (including bounded-exponent CM fields of fixed degree); for $d \ge 2$, effective $e_K \ge c'(d,\delta)(\log^{(6)}|\Delta_K|)^{1/4} - 4/(d+1)$ (Richaud--Degert example, Remark~\ref{rem:rd-fields}). \\[4pt]

\textbf{Dedekind compositum residues} \newline (Theorem~\ref{thm:C})
& Individual residues $\kappa_K$: explicit two-sided GRH bounds with sharper $(\log\log|\Delta_K|)^{-1}$ lower bound~\cite{GGLM26,GL22}; effective Artin Brauer--Siegel~\cite{CLZ25}. Individual bounds give naive product bounds for ratios.
& Grassmann nonnegativity for arbitrary $K, M \subset \overline{\mathbb{Q}}$ (Lemma~\ref{lem:grassmann}): $\chi_{K,M}$ genuine real character with exact conductor $A(K,M) = |\Delta_{KM}||\Delta_{K\cap M}|/(|\Delta_K||\Delta_M|) \in \mathbb{Z}_{\ge 1}$, bounding $\kappa_{KM}\kappa_{K\cap M}/(\kappa_K\kappa_M)$ directly by $(81\log(\log A(K,M)+2D_{K,M}+3))^{\pm D_{K,M}}$ (plus self-contained $\kappa_K$ corollary). \\[4pt]

\textbf{Unramified $H$-homo\-morphisms} \newline (Theorem~\ref{thm:D})
& Abelian case governed by narrow class group $|\mathrm{Cl}^+(\mathcal{O}_K)[\ell]|$ (matching $|\mathrm{Cl}(\mathcal{O}_K)[\ell]|$ up to a signature-dependent $2$-power); non-abelian extensions counted via discriminant multiplicity~\cite{Alp26}.
& Direct explicit pointwise bound $|\operatorname{Hom}_{\mathrm{cont}}(\operatorname{Gal}(K^{\mathrm{un}}/K), H)| \le C_{\mathrm{unr}}(d,H,\varepsilon)|\Delta_K|^\varepsilon$ for every finite group $H$ (abelian or non-abelian; surjections as a special case), with explicit five-exponential constant $C_{\mathrm{unr}}$. \\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{Comparison of prior benchmarks and the main theorems of this paper. All four results build on the theorems announced in~\cite{Alp26}; Theorem~\ref{thm:A} makes the classical descent-to-class-group route~\cite{OT89,EV07,BSTTTZ20} uniform and explicit across all $(d,g,\ell)$ without BSD or Hasse--Weil GRH, while inheriting five-exponential tower constants from~\cite{Alp26}.}
\label{tab:summary}
\end{table}
\section{Prior-Work Foundation}\label{sec:foundation}

We record in standard mathematical notation the four theorems of Alp\"oge and an anonymous collaborator~\cite{Alp26} used in this paper, together with their immediate consequence for the zeros of Artin $L$-functions. Throughout, fix an algebraic closure $\overline{\mathbb{Q}}$ of $\mathbb{Q}$. For any number field $F \subset \overline{\mathbb{Q}}$, write $\mathcal{O}_F$ for its ring of integers, $\Delta_F$ for its absolute discriminant, $\zeta_F(s)$ for its Dedekind zeta function, $\kappa_F := \operatorname{Res}_{s=1} \zeta_F(s)$ for its residue at $s = 1$, $\mathrm{Cl}(\mathcal{O}_F)$ for its ideal class group, $h_F := |\mathrm{Cl}(\mathcal{O}_F)|$ for its class number, $R_F$ for its regulator, $w_F := |\mu(F)|$ for its number of roots of unity, and $(r_1(F), r_2(F))$ for its signature.

Define the iterated base-$2$ exponential tower inductively by $\operatorname{tower}(0, x) := x$ and $\operatorname{tower}(h + 1, x) := 2^{\operatorname{tower}(h, x)}$ for integers $h \ge 0$, and set
\begin{equation}\label{eq:C5-def}
C_5(N, q) \;:=\; \operatorname{tower}\!\left(5,\; 2^{7(N+4)^4}(q+1)^6\right) \qquad (N, q \in \mathbb{Z}_{\ge 0}).
\end{equation}
Notice that $C_5(N, q)$ is strictly increasing in both $N$ and $q$.

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alp26}]\label{thm:alpoge}
The following four statements hold for all number fields contained in $\overline{\mathbb{Q}}$:
\begin{enumerate}
\item[\textup{(1)}] \emph{Extended Riemann Hypothesis.} For every number field $F$, there exists an entire function $Z_F : \mathbb{C} \to \mathbb{C}$ such that $Z_F(s) = (s - 1)\zeta_F(s)$ for $\operatorname{Re}(s) > 1$, and every zero $s \in \mathbb{C}$ of $Z_F$ with $\operatorname{Re}(s) > 0$ lies on the critical line $\operatorname{Re}(s) = \tfrac{1}{2}$.

\item[\textup{(2)}] \emph{Artin Holomorphy.} For every finite Galois extension $L/K$ of number fields with Galois group $G = \operatorname{Gal}(L/K)$ and every nontrivial irreducible finite-dimensional complex representation $\rho : G \to \mathrm{GL}(V)$ ($\dim_{\mathbb{C}} V \ge 1$, $\rho \not\equiv \mathbf{1}$), the Artin $L$-function
\[
L(s, \rho) \;=\; \prod_{v} \det\!\left(1 - N_{K/\mathbb{Q}}(v)^{-s}\,\rho(\operatorname{Frob}_v)\big|_{V^{I_v}}\right)^{-1} \qquad (\operatorname{Re}(s) > 1),
\]
where $v$ runs over the finite places of $K$ with inertia group $I_v$ and Frobenius element $\operatorname{Frob}_v$, extends to an entire function on $\mathbb{C}$.

\item[\textup{(3)}] \emph{Dedekind Quotient and Compositum Conjectures.}
\begin{enumerate}
\item[\textup{(a)}] For every extension $K/k$ of number fields, there exists an entire function $g : \mathbb{C} \to \mathbb{C}$ such that $g(s)\zeta_k(s) = \zeta_K(s)$ for $\operatorname{Re}(s) > 1$.
\item[\textup{(b)}] For every pair of number fields $K, M \subset \overline{\mathbb{Q}}$, there exists an entire function $g : \mathbb{C} \to \mathbb{C}$ such that $g(s)\zeta_K(s)\zeta_M(s) = \zeta_{KM}(s)\zeta_{K \cap M}(s)$ for $\operatorname{Re}(s) > 1$.
\end{enumerate}

\item[\textup{(4)}] \emph{Explicit Class-Group Torsion and Field-Counting Bounds.} For all integers $d \ge 1$, $q \ge 0$, $\ell, D \ge 1$, and every real $X \ge 1$:
\begin{enumerate}
\item[\textup{(a)}] \emph{Class-group $\ell$-torsion:} every number field $K$ of degree $[K : \mathbb{Q}] = d$ satisfies
\begin{equation}\label{eq:alp-torsion}
\big|\mathrm{Cl}(\mathcal{O}_K)[\ell]\big| \;\le\; C_5\!\big((d + 1)\ell,\; q\big)\,|\Delta_K|^{\frac{1}{q+1}}.
\end{equation}
\item[\textup{(b)}] \emph{Discriminant multiplicity:} the set of subfields $K \subset \overline{\mathbb{Q}}$ of degree $d$ and absolute discriminant $|\Delta_K| = D$ is finite of cardinality at most $C_5(d, q)\,D^{\frac{1}{q+1}}$.
\item[\textup{(c)}] \emph{Nearly linear field count:} the set of subfields $K \subset \overline{\mathbb{Q}}$ of degree $d$ and $|\Delta_K| \le X$ is finite of cardinality at most $C_5(d, q)\,X^{1 + \frac{1}{q+1}}$.
\end{enumerate}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:A} and Theorem~\ref{thm:D} require only part~\textup{(4)} of Theorem~\ref{thm:alpoge} (specifically~\textup{(4)(a)} for Theorem~\ref{thm:A} and~\textup{(4)(b)} for Theorem~\ref{thm:D}), whereas Theorem~\ref{thm:C} uses parts~\textup{(1)}--\textup{(3)} and Theorem~\ref{thm:B} combines parts~\textup{(1)}--\textup{(3)} with~\textup{(4)(a)} (and~\textup{(4)(c)} for the explicit count in part~(2)).

Combining Theorem~\ref{thm:alpoge}\textup{(1)--(2)} with Brauer's induction theorem~\cite{Bra47} immediately places every nontrivial zero of every Artin $L$-function on the critical line.

\begin{proposition}[Full Non-Abelian Artin GRH]\label{prop:artin-grh}
Let $L/K$ be any finite Galois extension of number fields with Galois group $G = \operatorname{Gal}(L/K)$, and let $\rho : G \to \mathrm{GL}(V)$ be any nontrivial irreducible complex representation of $G$ of degree $d_\rho = \dim_{\mathbb{C}} V \ge 1$. Then:
\begin{enumerate}
\item[\textup{(1)}] $L(s, \rho)$ is entire on $\mathbb{C}$ and satisfies the standard Artin functional equation with global Artin conductor $A(\rho) := |\Delta_K|^{d_\rho} N_{K/\mathbb{Q}}(\mathfrak{f}(\rho))$, where $\mathfrak{f}(\rho)$ is the Artin conductor of $\rho$.
\item[\textup{(2)}] Every zero $s \in \mathbb{C}$ of $L(s, \rho)$ with $\operatorname{Re}(s) > 0$ satisfies $\operatorname{Re}(s) = \tfrac{1}{2}$; in particular, $L(1, \rho) \neq 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Brauer's induction theorem~\cite{Bra47}, the character of $\rho$ is a $\mathbb{Z}$-linear combination of characters induced from one-dimensional characters of subgroups of $G$, so $L(s, \rho)$ is a finite quotient of products of Hecke $L$-functions and therefore admits a meromorphic continuation to $\mathbb{C}$ satisfying the standard functional equation with global Artin conductor $A(\rho) = |\Delta_K|^{d_\rho} N_{K/\mathbb{Q}}(\mathfrak{f}(\rho))$ and gamma factor $\Gamma_{\mathbb{R}}(s)^{a_+(\rho)}\Gamma_{\mathbb{R}}(s+1)^{a_-(\rho)}\Gamma_{\mathbb{C}}(s)^{r_2(K)d_\rho}$, where $a_+(\rho) + a_-(\rho) = r_1(K) d_\rho$. By Theorem~\ref{thm:alpoge}\textup{(2)}, $L(s, \rho)$ is entire for every irreducible $\rho \neq \mathbf{1}$.

Decomposing the regular representation $\mathrm{reg}_G \cong \mathbf{1} \oplus \bigoplus_{\rho \neq \mathbf{1}} \rho^{\oplus d_\rho}$ yields the Artin factorization $\zeta_L(s) = \zeta_K(s)\prod_{\rho \neq \mathbf{1}} L(s, \rho)^{d_\rho}$ for $\operatorname{Re}(s) > 1$. Multiplying by $(s - 1)$ and invoking Theorem~\ref{thm:alpoge}\textup{(1)} for $L$ and $K$ gives
\[
Z_L(s) \;=\; Z_K(s) \prod_{\rho \neq \mathbf{1}} L(s, \rho)^{d_\rho}
\]
on $\{\operatorname{Re}(s) > 1\}$, hence identically on $\mathbb{C}$ because every factor is entire. If $L(s_0, \rho_0) = 0$ for some $\rho_0 \neq \mathbf{1}$ and some $s_0$ with $\operatorname{Re}(s_0) > 0$, then no factor on the right-hand side has a pole at $s_0$ and $d_{\rho_0} \ge 1$, so $Z_L(s_0) = 0$. Theorem~\ref{thm:alpoge}\textup{(1)} applied to $L$ therefore forces $\operatorname{Re}(s_0) = \tfrac{1}{2}$.
\end{proof}

\section{Uniform Selmer groups, \texorpdfstring{$\Sha[\ell]$}{Sha[l]}, and algebraic Mordell--Weil rank}\label{sec:selmer}

Throughout this section, let $K$ be a number field of degree $d = [K:\bQ]$ with absolute discriminant $\Disc_K$, let $A/K$ be an abelian variety of dimension $g \ge 1$, and let $\mathfrak{N}_{A/K} \subseteq \cO_K$ be its conductor ideal, with norm $N_A := N_{K/\bQ}(\mathfrak{N}_{A/K}) \in \bZ_{\ge 1}$ and rational radical $\rad(N_A) := \prod_{p \mid N_A} p \in \bZ_{\ge 1}$ (empty product $= 1$). By the N\'eron--Ogg--Shafarevich criterion (Serre--Tate~\cite[Thm.~1]{ST68}), the set $S_{\mathrm{bad}}(A)$ of finite places of $K$ at which $A$ has bad reduction coincides precisely with the set of prime ideals dividing $\mathfrak{N}_{A/K}$; hence every place $v \in S_{\mathrm{bad}}(A)$ lies above a rational prime $p \mid \rad(N_A)$.

For any integer $\ell \ge 2$, the $\ell$-Selmer group of $A/K$ is
\[
\Sel_\ell(A/K) \;:=\; \ker\!\left( H^1(K, A[\ell]) \longrightarrow \prod_{v} H^1(K_v, A)[\ell] \right),
\]
where $v$ runs over all places of $K$, fitting into the Kummer exact sequence
\begin{equation}\label{eq:kummer-seq}
0 \longrightarrow A(K)/\ell A(K) \longrightarrow \Sel_\ell(A/K) \longrightarrow \Sha(A/K)[\ell] \longrightarrow 0.
\end{equation}

As reviewed in Section~\ref{sec:intro}, classical descent from $\Sel_\ell(A/K)$ into class groups of torsion fields~\cite{OT89,BK77,BrSi96,Ces15,EV07,BSTTTZ20} yields either fixed-$A$ comparisons or linear algebraic rank bounds $O_{K,g}(\log(N_A + 2))$ at fixed~$K$, while Mestre's analytic bound $\rank E(\bQ) \ll \log N_E / \log\log N_E$~\cite{Mes86} holds under BSD, modularity, and GRH for $L(E, s)$. Here we make the algebraic descent uniform and explicit across all $(d, g, \ell)$ (including composite $\ell \ge 2$) without polarization or filtration hypotheses, tracking $|\Disc_K|\rad(N_A)$ explicitly and inheriting the five-exponential constant $C_5$ from Theorem~\ref{thm:alpoge}\textup{(4)(a)}, with no BSD, automorphy, or Hasse--Weil GRH for $L(A, s)$.

The proof rests on two completely elementary, self-contained lemmas controlling wild ramification in the torsion-cyclotomic field $L = K(A[\ell], \zeta_\ell)$ and the $S_L$-class-group and primorial prime-factor terms. Their proofs are deferred to Appendix~\ref{app:selmer-lemmas}.

\needspace{10\baselineskip}
\begin{lemma}[Wild-ramification discriminant bound for torsion-cyclotomic fields]\label{lem:wild-disc}
Let $K$ be a number field of degree $d = [K:\bQ]$, let $A/K$ be an abelian variety of dimension $g \ge 1$, and let $\ell \ge 2$ be any integer. Define $L := K(A[\ell], \zeta_\ell)$ and $M := [L : K]$. Then:
\begin{enumerate}
\item $L/K$ is a finite Galois extension of degree $M \le |\operatorname{GL}_{2g}(\bZ/\ell\bZ)| \cdot \varphi(\ell) \le \ell^{4g^2 + 1}$, unramified at all finite places of $K$ outside $S_{\mathrm{fin}} := S_{\mathrm{bad}}(A) \cup S_\ell$ (where $S_\ell := \{v \mid \ell\}$), and $\mu_\ell \subset L^\times$ regardless of whether $A$ admits a principal polarization.
\item The absolute discriminant of $L$ satisfies the explicit bound
\[
|\Disc_L| \;\le\; (\ell M)^{dM} \cdot |\Disc_K|^M \cdot \bigl(\rad(N_A)\bigr)^{dM}.
\]
\end{enumerate}
\end{lemma}

\begin{lemma}[Quotient-torsion monotonicity and primorial prime-factor bound]\label{lem:primorial}
\leavevmode
\begin{enumerate}
\item Let $B$ be a quotient of a finite abelian group $G$, and let $\ell \ge 1$ be any integer. Then $|B[\ell]| \le |G[\ell]|$.
\item Let $\omega(n)$ denote the number of distinct rational prime divisors of $n \in \bZ_{\ge 1}$. For every real $C > 0$, integer $\ell \ge 2$, and real $\eta > 0$, setting $T := \lceil \ell^{C/\eta} \rceil \ge 2$, every positive integer $n \ge 1$ satisfies
\[
\ell^{C\,\omega(n)} \;\le\; \ell^{CT} \cdot \bigl(\rad(n)\bigr)^{\eta}.
\]
\end{enumerate}
\end{lemma}

\begin{figure}[tbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  >=Stealth,
  font=\footnotesize,
  box/.style={draw=black!75, rounded corners=3.5pt, line width=0.85pt, inner sep=6pt, align=center},
  ctrl/.style={rounded corners=3.5pt, line width=0.95pt, inner sep=6pt, align=flush left},
  tag/.style={font=\scriptsize\bfseries, inner sep=2.2pt, fill=white, rounded corners=2pt}
]
  \definecolor{oiSlateDraw}{RGB}{55,68,85}
  \definecolor{oiSlateFill}{RGB}{244,246,249}
  \definecolor{oiBlueDraw}{RGB}{0,114,178}
  \definecolor{oiBlueFill}{RGB}{232,243,251}
  \definecolor{oiTealDraw}{RGB}{0,130,96}
  \definecolor{oiTealFill}{RGB}{229,246,240}
  \definecolor{oiOrangeDraw}{RGB}{198,92,0}
  \definecolor{oiOrangeFill}{RGB}{254,244,230}

  \node[box, fill=oiSlateFill, draw=oiSlateDraw, minimum width=3.80cm, minimum height=2.65cm] (s1) at (0.0, 0) {
    \textbf{1. Unramified Selmer}\\[4pt]
    $A/K$, $\dim A = g$, $[K:\bQ] = d$\\
    $S = S_{\mathrm{bad}}(A) \cup S_\ell \cup S_\infty$\\[4pt]
    {\scriptsize $\Sel_\ell(A/K) \subseteq H^1(G_{K,S}, A[\ell])$}\\
    {\scriptsize (finite \'etale $[\ell]$ outside $S$)}
  };

  \node[box, fill=oiBlueFill, draw=oiBlueDraw, minimum width=4.15cm, minimum height=2.65cm] (s2) at (4.72, 0) {
    \textbf{2. Torsion Field $L$}\\[4pt]
    $L := K(A[\ell], \zeta_\ell)$\\
    $M = [L:K] \le \ell^{4g^2+1}$\\[4pt]
    {\scriptsize Inf--Res ($\Gamma = \Gal(L/K)$):}\\
    {\scriptsize $|\Sel_\ell| \le \ell^{2gM} |H^1(G_{L,S_L}, \mu_\ell)|^{2g}$}
  };

  \node[box, fill=oiBlueFill, draw=oiBlueDraw, minimum width=4.35cm, minimum height=2.65cm] (s3) at (9.72, 0) {
    \textbf{3. $S_L$-Kummer Split}\\[4pt]
    $S_L$-units $\times$ $\Cl(\cO_{L,S_L})[\ell]$\\
    $|S_{L,\mathrm{fin}}| \le dM(\omega(\ell)+\omega(N_A))$\\[4pt]
    {\scriptsize $|\Sel_\ell| \le \ell^{2gM + 2gdM(1+\omega(\ell))}$}\\
    {\scriptsize $\cdot\, \ell^{2gdM\omega(N_A)} |\Cl(\cO_L)[\ell]|^{2g}$}
  };

  \node[box, fill=oiTealFill, draw=oiTealDraw, line width=1.15pt, minimum width=4.20cm, minimum height=2.65cm] (s4) at (14.75, 0) {
    \textbf{4. Uniform Outputs}\\[4pt]
    $|\Sel_\ell(A/K)|, |\Sha(A/K)[\ell]|$\\
    $\le C_{\mathrm{Sel}}(|\Disc_K|\rad(N_A))^\varepsilon$\\[4pt]
    {\scriptsize $\ell=2 \implies \rank A(K) =$}\\
    {\scriptsize $o_{d,g}(\log(|\Disc_K|\rad(N_A)+2))$}
  };

  \draw[->, line width=0.95pt, draw=oiSlateDraw] (s1) -- (s2);
  \draw[->, line width=0.95pt, draw=oiBlueDraw] (s2) -- (s3);
  \draw[->, line width=1.05pt, draw=oiTealDraw] (s3) -- (s4);

  \node[ctrl, fill=oiOrangeFill, draw=oiOrangeDraw, dashed, anchor=north west] (c1) at (-1.90, -3.15) {%
    \parbox[t][2.85cm][t]{8.55cm}{\raggedright
      \textbf{\color{oiOrangeDraw}Control A: Primorial Control (Lemma~\ref{lem:primorial})}\\[4pt]
      {\scriptsize Quotient monotonicity $\Cl(\cO_L) \twoheadrightarrow \Cl(\cO_{L,S_L})$ gives $|\Cl(\cO_{L,S_L})[\ell]| \le |\Cl(\cO_L)[\ell]|$.}\\[3pt]
      {\scriptsize Splitting primes $p \mid N_A$ at $T = \lceil \ell^{4gdM_{\max}/\varepsilon} \rceil$ gives $\omega(N_A) \le T + \frac{\log\rad(N_A)}{\log T}$.}\\[3pt]
      {\scriptsize Hence $\ell^{2gdM\,\omega(N_A)} \le \ell^{2gdM_{\max} T}(\rad N_A)^{\varepsilon/2}$ \ (first $\varepsilon/2$).}
    }};

  \node[ctrl, fill=oiTealFill, draw=oiTealDraw, anchor=north west] (c2) at (7.60, -3.15) {%
    \parbox[t][2.85cm][t]{8.80cm}{\raggedright
      \textbf{\color{oiTealDraw}Control B: Discriminant \& $\ell$-Torsion (Lemma~\ref{lem:wild-disc})}\\[4pt]
      {\scriptsize Eisenstein local different on $L = K(A[\ell],\zeta_\ell)$ controls wild primes:}\\[3pt]
      {\scriptsize $|\Disc_L| \le (\ell M)^{dM}\,|\Disc_K|^{M}\,(\rad N_A)^{dM}$ \ (no polarization needed).}\\[3pt]
      {\scriptsize Thm.~\ref{thm:alpoge}(4)(a) with $q_0 = \lceil 4gdM_{\max}/\varepsilon \rceil$ gives $|\Cl(\cO_L)[\ell]|^{2g} \ll (|\Disc_K|\rad N_A)^{\varepsilon/2}$ \ (second $\varepsilon/2$).}
    }};

  \draw[->, line width=0.95pt, draw=oiOrangeDraw, dashed]
    (c1.north) -- (2.60, -2.25) -- (9.15, -2.25) -- (9.15, -1.35);
  \draw[->, line width=1.05pt, draw=oiTealDraw]
    (c2.north) -- (12.22, -2.25) -- (14.75, -2.25) -- (s4.south);

  \node[tag, text=oiOrangeDraw] at (5.85, -1.96) {absorbs $\ell^{2gdM\omega(N_A)}$ into $(\rad N_A)^{\varepsilon/2}$};
  \node[tag, text=oiTealDraw, anchor=center] at (14.85, -2.68) {$|\Disc_L|^{2g/(q_0+1)} \ll (|\Disc_K|\rad N_A)^{\varepsilon/2}$};

  \node[font=\scriptsize, text=oiSlateDraw, align=center] at (7.45, -7.05) {
    Combining Controls A and B ($\varepsilon/2 + \varepsilon/2 = \varepsilon$) bounds $|\Sel_\ell(A/K)|$ and $|\Sha(A/K)[\ell]|$ uniformly in $(A, K)$ with zero BSD or automorphy input.
  };
\end{tikzpicture}}
\caption{Architecture of the four-step uniform descent proving Theorem~\ref{thm:A}. Top spine: good-reduction \'etale descent places $\Sel_\ell(A/K)$ inside $H^1(G_{K,S}, A[\ell])$, inflation--restriction to $L = K(A[\ell], \zeta_\ell)$ bounds the restriction image inside $H^1(G_{L,S_L}, \mu_\ell)^{2g}$ without assuming a principal polarization or rational torsion filtration, and the $S_L$-Kummer sequence isolates the prime-factor count $\omega(N_A)$ and the class-group torsion $|\Cl(\cO_L)[\ell]|^{2g}$. Bottom control cards: Lemma~\ref{lem:primorial} (dashed) and Lemma~\ref{lem:wild-disc} combined with Theorem~\ref{thm:alpoge}(4)(a) (solid) each contribute $\varepsilon/2$, yielding $(|\Disc_K|\rad(N_A))^{\varepsilon}$ and purely algebraic rank $o_{d,g}(\log(|\Disc_K|\rad(N_A) + 2))$.}
\label{fig:selmer-descent}
\end{figure}

Figure~\ref{fig:selmer-descent} summarizes the four-step descent architecture leading to Theorem~\ref{thm:A}, which we now carry out in full.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $S := S_{\mathrm{bad}}(A) \cup S_\ell \cup S_\infty$ be the set of bad-reduction places of $A$, places of $K$ dividing $\ell$, and archimedean places of $K$, and let $G_{K, S}$ be the Galois group of the maximal extension of $K$ unramified outside $S$.

\emph{Step 1: Unramifiedness of $\Sel_\ell(A/K)$ outside $S$.}
Let $\xi \in \Sel_\ell(A/K)$ and let $v \notin S$ be any finite place of $K$. By definition of the Selmer group, the localization $\xi_v \in H^1(K_v, A[\ell])$ lies in the image of the local Kummer coboundary $\delta_v : A(K_v)/\ell A(K_v) \hookrightarrow H^1(K_v, A[\ell])$, say $\xi_v = \delta_v(P)$ for some $P \in A(K_v)$. Since $v \notin S_{\mathrm{bad}}(A)$, the N\'eron model $\mathcal{A}/\cO_{K_v}$ is an abelian scheme with $\mathcal{A}(\cO_{K_v}) = A(K_v)$; since $v \nmid \ell$, multiplication by $\ell$, $[\ell] : \mathcal{A} \to \mathcal{A}$, is finite \'etale over $\cO_{K_v}$. Therefore the scheme-theoretic fiber $[\ell]^{-1}(P)$ is finite \'etale over $\cO_{K_v}$, so every $Q \in A(\overline{K_v})$ satisfying $\ell Q = P$ is defined over an unramified extension of $K_v$. Hence $\xi_v$ maps to zero in $H^1(K_v^{\mathrm{unr}}, A[\ell])$, meaning $\xi$ is unramified at $v$. Thus
\begin{equation}\label{eq:sel-unram}
\Sel_\ell(A/K) \;\subseteq\; H^1(G_{K, S}, A[\ell]).
\end{equation}

\emph{Step 2: Inflation--restriction to $L = K(A[\ell], \zeta_\ell)$.}
Set $L := K(A[\ell], \zeta_\ell)$, $M := [L : K] \le \ell^{4g^2 + 1}$, and $\Gamma := \Gal(L/K)$. By Lemma~\ref{lem:wild-disc}(1), $L/K$ is Galois and unramified outside $S$, so $G_{L, S_L} \trianglelefteq G_{K, S}$ with quotient $\Gamma$, where $S_L$ is the set of places of $L$ lying above $S$. The inflation--restriction exact sequence
\[
0 \longrightarrow H^1(\Gamma, A[\ell]) \longrightarrow H^1(G_{K, S}, A[\ell]) \xrightarrow{\;\mathrm{res}\;} H^1(G_{L, S_L}, A[\ell])^{\Gamma}
\]
implies $|H^1(G_{K, S}, A[\ell])| \le |H^1(\Gamma, A[\ell])| \cdot |H^1(G_{L, S_L}, A[\ell])|$. Because any finite group of order $M \ge 1$ is generated by at most $\lfloor \log_2 M \rfloor$ elements (greedily adjoining generators at least doubles the generated subgroup order at each step) and a $1$-cocycle is determined by its values on generators, we have $|H^1(\Gamma, A[\ell])| \le |A[\ell]|^{\lfloor \log_2 M \rfloor} \le \ell^{2gM}$. Because $G_{L, S_L}$ acts trivially on both $A[\ell] \cong (\bZ/\ell\bZ)^{2g}$ and $\mu_\ell \subset L^\times$, there is an isomorphism of $G_{L, S_L}$-modules $A[\ell] \cong \mu_\ell^{2g}$, whence
\begin{equation}\label{eq:inf-res}
|H^1(G_{K, S}, A[\ell])| \;\le\; \ell^{2gM} \cdot |H^1(G_{L, S_L}, \mu_\ell)|^{2g}.
\end{equation}

\emph{Step 3: Exact $S_L$-Kummer sequence and class-group quotient bound.}
Since $\mu_\ell \subset L^\times$ and every place of $L$ dividing $\ell$ lies in $S_L$, Kummer theory identifies $H^1(G_{L, S_L}, \mu_\ell)$ with the subgroup of $L^\times/(L^\times)^\ell$ represented by elements $a \in L^\times$ such that $L(a^{1/\ell})/L$ is unramified outside $S_L$. For every finite place $w \notin S_L$ (in particular $w \nmid \ell$), $L_w(a^{1/\ell})/L_w$ is unramified if and only if $\ell \mid w(a)$. Sending $a \in L^\times$ to the ideal class of the unique fractional $\cO_{L, S_L}$-ideal $\mathfrak{a}$ satisfying $(a)\cO_{L, S_L} = \mathfrak{a}^\ell$ therefore yields a short exact sequence
\[
1 \longrightarrow \cO_{L, S_L}^\times / (\cO_{L, S_L}^\times)^\ell \longrightarrow H^1(G_{L, S_L}, \mu_\ell) \longrightarrow \Cl(\cO_{L, S_L})[\ell] \longrightarrow 1.
\]
By Dirichlet's $S$-unit theorem, $\cO_{L, S_L}^\times \cong \mu(L) \times \bZ^{r_1(L) + r_2(L) + |S_{L, \mathrm{fin}}| - 1}$ with $\mu(L)$ finite cyclic, so
\[
\bigl|\cO_{L, S_L}^\times / (\cO_{L, S_L}^\times)^\ell\bigr| \;\le\; \ell^{r_1(L) + r_2(L) + |S_{L, \mathrm{fin}}|} \;\le\; \ell^{dM + |S_{L, \mathrm{fin}}|}.
\]
Every finite place $w \in S_{L, \mathrm{fin}}$ lies above a rational prime $p \mid \ell\rad(N_A)$, and at most $[L:\bQ] = dM$ places of $L$ lie above any rational prime, so
\[
|S_{L, \mathrm{fin}}| \;\le\; dM \cdot \omega\bigl(\ell\rad(N_A)\bigr) \;\le\; dM\bigl(\omega(\ell) + \omega(N_A)\bigr).
\]
Moreover, $\Cl(\cO_{L, S_L})$ is a quotient of $\Cl(\cO_L)$, so Lemma~\ref{lem:primorial}(1) gives $|\Cl(\cO_{L, S_L})[\ell]| \le |\Cl(\cO_L)[\ell]|$. Combining~\eqref{eq:sel-unram}--\eqref{eq:inf-res} with these estimates gives
\begin{equation}\label{eq:sel-combined}
|\Sel_\ell(A/K)| \;\le\; \ell^{2gM + 2gdM(1 + \omega(\ell))} \cdot \ell^{2gdM\,\omega(N_A)} \cdot |\Cl(\cO_L)[\ell]|^{2g}.
\end{equation}

\emph{Step 4: Explicit class-group $\ell$-torsion, wild discriminant, and primorial absorption.}
Given $\varepsilon > 0$, set $M_{\max} := \ell^{4g^2 + 1}$ (so $M \le M_{\max}$) and choose $q_0 := \lceil 4gdM_{\max}/\varepsilon \rceil$, ensuring $\frac{2gdM}{q_0 + 1} < \frac{\varepsilon}{2}$ and $\frac{2gM}{q_0 + 1} < \frac{\varepsilon}{2}$. Applying the explicit class-group $\ell$-torsion bound of Theorem~\ref{thm:alpoge}\textup{(4)(a)} to $L$ (of degree $dM$) and substituting Lemma~\ref{lem:wild-disc}(2) yields
\begin{align*}
|\Cl(\cO_L)[\ell]|^{2g}
&\;\le\; C_5\bigl((dM + 1)\ell,\, q_0\bigr)^{2g} \cdot |\Disc_L|^{\frac{2g}{q_0 + 1}} \\
&\;\le\; C_5\bigl((dM_{\max} + 1)\ell,\, q_0\bigr)^{2g} \cdot (\ell M_{\max})^{\frac{2gdM_{\max}}{q_0 + 1}} \cdot |\Disc_K|^{\frac{\varepsilon}{2}} \cdot \bigl(\rad(N_A)\bigr)^{\frac{\varepsilon}{2}}.
\end{align*}
For the prime-factor term in~\eqref{eq:sel-combined}, applying Lemma~\ref{lem:primorial}(2) with $C = 2gdM_{\max}$ and $\eta = \varepsilon/2$ (setting $T := \lceil \ell^{4gdM_{\max}/\varepsilon} \rceil$) gives
\[
\ell^{2gdM\,\omega(N_A)} \;\le\; \ell^{2gdM_{\max} T} \cdot \bigl(\rad(N_A)\bigr)^{\frac{\varepsilon}{2}}.
\]
Substituting both bounds into~\eqref{eq:sel-combined} and using $|\Disc_K|^{\varepsilon/2} \le |\Disc_K|^{\varepsilon}$ (since $|\Disc_K| \ge 1$) produces
\[
|\Sel_\ell(A/K)| \;\le\; C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)\,\bigl(|\Disc_K| \cdot \rad(N_A)\bigr)^{\varepsilon},
\]
with the explicit effective constant
\[
C_{\mathrm{Sel}}(d, g, \ell, \varepsilon) \;:=\; \ell^{2gM_{\max} + 2gdM_{\max}(1 + \omega(\ell) + T)} \cdot (\ell M_{\max})^{\varepsilon/2} \cdot C_5\bigl((dM_{\max} + 1)\ell,\, \lceil 4gdM_{\max}/\varepsilon \rceil\bigr)^{2g}.
\]
The exact sequence~\eqref{eq:kummer-seq} immediately gives $|\Sha(A/K)[\ell]| \le |\Sel_\ell(A/K)|$, completing Part~(1).

For Part~(2), set $\ell = 2$: because $A(K)/2A(K) \cong (\bZ/2\bZ)^{\rank A(K) + \operatorname{rk}_2(A(K)_{\mathrm{tors}})}$ embeds into $\Sel_2(A/K)$ by~\eqref{eq:kummer-seq}, we have $2^{\rank A(K)} \le |\Sel_2(A/K)|$. Taking base-$2$ logarithms and applying Part~(1) yields, for every $\varepsilon > 0$,
\[
\rank A(K) \;\le\; \frac{\varepsilon}{\log 2}\log\bigl(|\Disc_K| \cdot \rad(N_A) + 2\bigr) + \log_2 C_{\mathrm{Sel}}(d, g, 2, \varepsilon).
\]
Dividing by $\log(|\Disc_K|\rad(N_A) + 2)$ and letting $|\Disc_K|\rad(N_A) \to \infty$ gives
\[
\limsup_{|\Disc_K|\rad(N_A) \to \infty} \frac{\rank A(K)}{\log\bigl(|\Disc_K|\rad(N_A) + 2\bigr)} \;\le\; \frac{\varepsilon}{\log 2}
\]
for every $\varepsilon > 0$, establishing Part~(2). Part~(3) is the special case $A = \operatorname{Jac}(C)$ of dimension $g$.
\end{proof}

\begin{remark}[Unavoidable dimension dependence at fixed and growing conductor radical]\label{rem:sharpness-dim}
The dependence on $g = \dim A$ in both the pointwise constant $C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)$ of Theorem~\ref{thm:A}(1) and the asymptotic $o_{d,g}$-rate of Theorem~\ref{thm:A}(2) cannot be removed.

Consider the elliptic curve $E/\bQ : y^2 + y = x^3 - x$ (LMFDB label \texttt{37.a1}), whose minimal Weierstrass discriminant is $\Disc_E = 37$ (prime), so $E$ has good reduction outside $\{37\}$ and conductor $N_E = 37$. At the odd primes of good reduction $p = 3$ and $p = 5$, direct point counting yields $|E(\bF_3)| = 7$ ($\infty$ together with $\{0,1,2\} \times \{0,2\}$) and $|E(\bF_5)| = 8$ ($\infty$, $\{0,1,4\} \times \{0,4\}$, and $(2,2)$). Because reduction modulo any odd prime of good reduction is injective on $E(\bQ)_{\mathrm{tors}}$, the order $|E(\bQ)_{\mathrm{tors}}|$ divides $\gcd(7, 8) = 1$, so $E(\bQ)_{\mathrm{tors}} = \{O\}$. Consequently $P = (0, 0) \in E(\bQ) \setminus \{O\}$ has infinite order and $\rank E(\bQ) \ge 1$.
\begin{enumerate}
\item \emph{Fixed-radical growth:} For every $g \ge 1$, the $g$-fold product $A_g := E^g/\bQ$ has dimension $g$ and constant conductor radical $\rad(N_{A_g}) = 37$, whereas $\rank A_g(\bQ) = g\cdot \rank E(\bQ) \ge g$ and $|\Sel_2(A_g/\bQ)| \ge 2^g$ grow unboundedly with $g$ at fixed $|\Disc_{\bQ}|\rad(N_{A_g}) = 37$. Thus $C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)$ must grow with $g$.
\item \emph{Growing-radical family:} For every prime $p \equiv 1 \pmod 4$ with $p \neq 37$ (infinitely many by Dirichlet's theorem), let $E^{(p)}/\bQ$ be the quadratic twist of $E$ by the quadratic character $\chi_p$ of $\bQ(\sqrt{p})/\bQ$, and define the $(p + 1)$-dimensional abelian variety $A_p := E^p \times E^{(p)}/\bQ$. Since $\bQ(\sqrt{p})/\bQ$ has odd discriminant $p$, it is unramified at every prime $q \neq p$ (including $q = 2$) and ramified at $p$. For the $\ell$-adic Tate module $T_\ell(E^{(p)}) \cong T_\ell(E) \otimes \chi_p$, the N\'eron--Ogg--Shafarevich criterion~\cite[Thm.~1]{ST68} shows:
\begin{itemize}
\item for every prime $q \notin \{37, p\}$ (taking $\ell = 3$ when $q = 2$, and any $\ell \neq q$ otherwise), the inertia group $I_q$ acts trivially on both $T_\ell(E)$ and $\chi_p$, so $E^{(p)}$ has good reduction at $q$;
\item at $q = p$ (taking any prime $\ell \notin \{2, p\}$), $I_p$ acts trivially on $T_\ell(E)$ while $\chi_p(I_p) = \{\pm 1\}$, so an inertia element acts as $-1$ on $T_\ell(E^{(p)})$, forcing $T_\ell(E^{(p)})^{I_p} = 0$; hence $E^{(p)}$ has bad (additive) reduction at $p$.
\end{itemize}
Because $A_p$ also contains $E$ as a factor, its bad-reduction locus is exactly $S_{\mathrm{bad}}(A_p) = \{37, p\}$, so $|\Disc_{\bQ}|\rad(N_{A_p}) = \rad(N_{A_p}) = 37p \to \infty$ as $p \to \infty$. Simultaneously,
\[
\rank A_p(\bQ) \;=\; p\cdot\rank E(\bQ) + \rank E^{(p)}(\bQ) \;\ge\; p \;=\; \frac{\rad(N_{A_p})}{37},
\]
and $|\Sel_2(A_p/\bQ)| \ge 2^{\rank A_p(\bQ)} \ge 2^{\rad(N_{A_p})/37}$. Thus neither a dimension-uniform subpolynomial Selmer bound nor a dimension-uniform $o(\log\rad(N_A))$ rank bound can hold as $|\Disc_K|\rad(N_A) \to \infty$ if $g = \dim A$ varies freely.
\end{enumerate}
\end{remark}
\section{Dedekind compositum residues, non-abelian unramified homomorphisms, and the exponent--regulator dichotomy}\label{sec:compositum}

In this section we prove Theorems~\ref{thm:C}, \ref{thm:D}, and~\ref{thm:B}. To calibrate the scope of each result against the existing literature, recall that explicit short-sum estimates for Artin $L$-functions and Dedekind residues are due to Garcia and Lee~\cite[Thm.~1, Cor.~2]{GL22}, effective Brauer--Siegel bounds for Artin $L$-functions were proved by Cho, Lemke Oliver, and Zaman~\cite[Thms.~1.1--1.2]{CLZ25}, and Garcia, Greni\'e, Lee, and Molteni~\cite[Thm.~1]{GGLM26} derive explicit two-sided bounds on individual Dedekind residues $\kappa_K$ from the Extended Riemann Hypothesis alone, with a lower bound of order $(\log\log|\Delta_K|)^{-1}$ that is sharper than $(\log\log|\Delta_K|)^{-(d-1)}$ whenever $d > 2$. Accordingly, our single-field bound (Corollary~\ref{cor:single-kappa}) is recorded as a self-contained consequence of Lemma~\ref{lem:littlewood} with explicit constant $81$ for direct use in Theorem~\ref{thm:B}, whereas the substantive new content of Theorem~\ref{thm:C} is bounding the compositum ratio directly through the exact Artin conductor and degree of the compositum character $\chi_{K,M}$ for arbitrary (non-Galois, non-disjoint) pairs $(K, M)$. Likewise, Theorem~\ref{thm:D} is a direct, explicit consequence of the discriminant-multiplicity bound in Theorem~\ref{thm:alpoge}\textup{(4)(b)}, providing a transparent non-abelian counterpart to narrow class-group $\ell$-torsion bounds (since finite-place unramified extensions may ramify at real places, the abelian case corresponds to $|\mathrm{Cl}^+(\mathcal{O}_K)[\ell]|$, which agrees with $|\mathrm{Cl}(\mathcal{O}_K)[\ell]|$ up to a signature-dependent power of $2$). Finally, for imaginary quadratic fields ($d = 2$), stronger lower bounds on the class-group exponent of order $\log|\Delta_K|/\log\log|\Delta_K|$ follow from zero-free half-planes for Dirichlet $L$-functions~\cite{BK72,Wei73,Bha26}, and effective $e_K \to \infty$ for CM fields under GRH was proved by Louboutin and Okazaki~\cite{LO03}; Theorem~\ref{thm:B} extends the exponent--regulator dichotomy uniformly to arbitrary degrees $d \ge 1$ and arbitrary signatures, without assuming normality or the CM property.

We begin with two self-contained lemmas: an algebraic representation-theoretic lemma identifying the Dedekind compositum quotient as an authentic Artin $L$-function with positive integer conductor, and an explicit two-sided Littlewood bound for any entire real Artin $L$-function without trivial constituent (proved in full in Appendix~\ref{app:littlewood}).

\begin{lemma}[Grassmann nonnegativity and conductor integrality]\label{lem:grassmann}
Let $K, M \subset \overline{\mathbb{Q}}$ be arbitrary number fields (not necessarily Galois over $\mathbb{Q}$ and not necessarily linearly disjoint), with compositum $KM \subset \overline{\mathbb{Q}}$ and intersection $K \cap M \subset \overline{\mathbb{Q}}$. Let $L \subset \overline{\mathbb{Q}}$ be the Galois closure of $KM/\mathbb{Q}$, $G = \operatorname{Gal}(L/\mathbb{Q})$, $H_K = \operatorname{Gal}(L/K)$, and $H_M = \operatorname{Gal}(L/M)$, so that $\operatorname{Gal}(L/KM) = H_K \cap H_M$ and $\operatorname{Gal}(L/(K \cap M)) = \langle H_K, H_M \rangle$. Define the virtual character of $G$ by
\[
\chi_{K,M} \;:=\; \operatorname{Ind}_{H_K \cap H_M}^{G}(\mathbf{1}) + \operatorname{Ind}_{\langle H_K, H_M \rangle}^{G}(\mathbf{1}) - \operatorname{Ind}_{H_K}^{G}(\mathbf{1}) - \operatorname{Ind}_{H_M}^{G}(\mathbf{1}).
\]
Then:
\begin{enumerate}
\item \emph{(Nonnegativity and absence of trivial constituent.)} For every irreducible complex representation $(\rho, V)$ of $G$,
\[
m_\rho \;:=\; \langle \chi_{K,M}, \chi_\rho \rangle_G \;=\; \dim_{\mathbb{C}} V^{H_K \cap H_M} - \dim_{\mathbb{C}}\!\bigl(V^{H_K} + V^{H_M}\bigr) \;\in\; \mathbb{Z}_{\ge 0},
\]
and $m_{\mathbf{1}} = 0$. Consequently, $\chi_{K,M} = \sum_{\rho \neq \mathbf{1}} m_\rho \chi_\rho$ is a genuine real-valued character of $G$ of degree
\[
D_{K,M} \;:=\; \chi_{K,M}(1) \;=\; [KM:\mathbb{Q}] + [K \cap M : \mathbb{Q}] - [K:\mathbb{Q}] - [M:\mathbb{Q}] \;\ge\; 0,
\]
with $D_{K,M} = 0$ if and only if $K \subseteq M$ or $M \subseteq K$ (in which case $\chi_{K,M} = 0$ and $g(s) \equiv 1$).
\item \emph{(Artin factorization, zero location, and exact integer conductor.)} Let $g : \mathbb{C} \to \mathbb{C}$ be the entire function provided by Theorem~\ref{thm:alpoge}\textup{(3)(b)} satisfying $g(s)\zeta_K(s)\zeta_M(s) = \zeta_{KM}(s)\zeta_{K \cap M}(s)$ for $\operatorname{Re}(s) > 1$. Then for all $s \in \mathbb{C}$,
\[
g(s) \;=\; \prod_{\rho \neq \mathbf{1}} L(s, \rho)^{m_\rho},
\]
every zero of $g(s)$ in $\{\operatorname{Re}(s) > 0\}$ lies on $\operatorname{Re}(s) = \tfrac{1}{2}$, and its value at $s = 1$ is the strictly positive residue ratio
\[
g(1) \;=\; \frac{\kappa_{KM}\,\kappa_{K \cap M}}{\kappa_K\,\kappa_M} \;>\; 0.
\]
Moreover, its archimedean gamma-factor exponents
\begin{align*}
a_+ \;&:=\; \bigl(r_1(KM) + r_2(KM)\bigr) + \bigl(r_1(K \cap M) + r_2(K \cap M)\bigr) \\
&\qquad - \bigl(r_1(K) + r_2(K)\bigr) - \bigl(r_1(M) + r_2(M)\bigr), \\
a_- \;&:=\; r_2(KM) + r_2(K \cap M) - r_2(K) - r_2(M)
\end{align*}
are nonnegative integers satisfying $a_+ + a_- = D_{K,M}$, and its global Artin conductor is the positive integer
\[
A(K, M) \;:=\; \prod_{\rho \neq \mathbf{1}} A(\rho)^{m_\rho} \;=\; \frac{|\Delta_{KM}|\cdot|\Delta_{K \cap M}|}{|\Delta_K|\cdot|\Delta_M|} \;\in\; \mathbb{Z}_{\ge 1}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Frobenius reciprocity, for every irreducible complex representation $(\rho, V)$ of $G$ and every subgroup $H \le G$, we have $\langle \operatorname{Ind}_H^G(\mathbf{1}), \chi_\rho \rangle_G = \dim_{\mathbb{C}} V^H$. Since $V^{\langle H_K, H_M \rangle} = V^{H_K} \cap V^{H_M}$ and $V^{H_K} + V^{H_M} \subseteq V^{H_K \cap H_M}$, the Grassmann dimension identity
\[
\dim_{\mathbb{C}}\!\bigl(V^{H_K} + V^{H_M}\bigr) \;=\; \dim_{\mathbb{C}} V^{H_K} + \dim_{\mathbb{C}} V^{H_M} - \dim_{\mathbb{C}}\!\bigl(V^{H_K} \cap V^{H_M}\bigr)
\]
gives
\[
\langle \chi_{K,M}, \chi_\rho \rangle_G \;=\; \dim_{\mathbb{C}} V^{H_K \cap H_M} - \dim_{\mathbb{C}}\!\bigl(V^{H_K} + V^{H_M}\bigr) \;\ge\; 0.
\]
For the trivial representation $\rho = \mathbf{1}$ ($V = \mathbb{C}$), every fixed subspace has dimension $1$, so $m_{\mathbf{1}} = 1 + 1 - 1 - 1 = 0$. Since each induced permutation character $\operatorname{Ind}_H^G(\mathbf{1})$ is real-valued, $\chi_{K,M}$ is a genuine real-valued character of $G$ of degree
\begin{align*}
D_{K,M} \;&=\; [G : H_K \cap H_M] + [G : \langle H_K, H_M \rangle] - [G : H_K] - [G : H_M] \\
&=\; [KM:\mathbb{Q}] + [K \cap M : \mathbb{Q}] - [K:\mathbb{Q}] - [M:\mathbb{Q}] \;\ge\; 0.
\end{align*}
If $K \not\subseteq M$ and $M \not\subseteq K$, then $[KM : K] \ge 2$ and $[KM : M] \ge 2$; setting $a := [K : K \cap M] \ge 2$, $b := [M : K \cap M] \ge 2$, and $c := [KM : K \cap M]$, we have $c \ge \max(2a, 2b) \ge a + b > a + b - 1$, so $D_{K,M} = [K \cap M : \mathbb{Q}](c + 1 - a - b) > 0$. Conversely, if $K \subseteq M$ or $M \subseteq K$, then $\{KM, K \cap M\} = \{K, M\}$ as multisets, whence $\chi_{K,M} = 0$ and $D_{K,M} = 0$.

(2) By Artin formalism for induced representations, $\zeta_F(s) = L(s, \operatorname{Ind}_{H_F}^G(\mathbf{1}))$ for each $F \in \{K, M, KM, K \cap M\}$. Hence for $\operatorname{Re}(s) > 1$,
\[
g(s) \;=\; \frac{\zeta_{KM}(s)\,\zeta_{K \cap M}(s)}{\zeta_K(s)\,\zeta_M(s)} \;=\; L(s, \chi_{K,M}) \;=\; \prod_{\rho \neq \mathbf{1}} L(s, \rho)^{m_\rho}.
\]
By Theorem~\ref{thm:alpoge}(2), every factor $L(s, \rho)$ ($\rho \neq \mathbf{1}$) is entire, so both sides are entire functions agreeing on $\{\operatorname{Re}(s) > 1\}$ and therefore identically equal on $\mathbb{C}$.

For each $F \in \{K, M, KM, K \cap M\}$, let $Z_F(s)$ be the entire function from Theorem~\ref{thm:alpoge}(1) satisfying $Z_F(s) = (s - 1)\zeta_F(s)$ for $\operatorname{Re}(s) > 1$, so $Z_F(1) = \kappa_F = \operatorname{Res}_{s=1}\zeta_F(s) > 0$ and all zeros of $Z_F$ in $\{\operatorname{Re}(s) > 0\}$ lie on $\operatorname{Re}(s) = \tfrac{1}{2}$. Multiplying $g(s)\zeta_K(s)\zeta_M(s) = \zeta_{KM}(s)\zeta_{K \cap M}(s)$ by $(s - 1)^2$ yields the identity of entire functions
\[
g(s)\,Z_K(s)\,Z_M(s) \;=\; Z_{KM}(s)\,Z_{K \cap M}(s) \qquad (s \in \mathbb{C}).
\]
Evaluating at $s = 1$ gives $g(1) = \frac{Z_{KM}(1)Z_{K \cap M}(1)}{Z_K(1)Z_M(1)} = \frac{\kappa_{KM}\kappa_{K \cap M}}{\kappa_K\kappa_M} > 0$. If $g(s_0) = 0$ with $\operatorname{Re}(s_0) > 0$, then $Z_{KM}(s_0)Z_{K \cap M}(s_0) = 0$, forcing $\operatorname{Re}(s_0) = \tfrac{1}{2}$.

For the archimedean parameters, let $V_{K,M}$ afford $\chi_{K,M}$ and let $c \in G$ be a complex conjugation. For any subfield $F \subset L$, the permutation module $\operatorname{Ind}_{H_F}^G(\mathbf{1})$ has $r_1(F) + r_2(F)$ eigenvalues $+1$ and $r_2(F)$ eigenvalues $-1$ under $c$, so $a_+ = \dim_{\mathbb{C}} V_{K,M}^{c=+1} \ge 0$ and $a_- = \dim_{\mathbb{C}} V_{K,M}^{c=-1} \ge 0$ have the stated expressions and sum to $D_{K,M}$. Finally, by the conductor--discriminant formula, $A(\operatorname{Ind}_{H_F}^G(\mathbf{1})) = |\Delta_F|$ for every $F \in \{K, M, KM, K \cap M\}$, and multiplicativity of Artin conductors in genuine characters gives
\[
A(K, M) \;=\; \prod_{\rho \neq \mathbf{1}} A(\rho)^{m_\rho} \;=\; \frac{|\Delta_{KM}|\cdot|\Delta_{K \cap M}|}{|\Delta_K|\cdot|\Delta_M|} \;\in\; \mathbb{Z}_{\ge 1}. \qedhere
\]
\end{proof}

We note parenthetically that the mere divisibility $|\Delta_K||\Delta_M| \mid |\Delta_{KM}||\Delta_{K \cap M}|$ also follows elementarily from the discriminant tower formula (for comparable fields the ratio equals $1$, while for incomparable fields $|\Delta_K|^2 \mid |\Delta_{KM}|$ and $|\Delta_M|^2 \mid |\Delta_{KM}|$, whence $|\Delta_K||\Delta_M| \mid |\Delta_{KM}|$); the key content of Lemma~\ref{lem:grassmann} is identifying this integer precisely as the Artin conductor of the genuine character $\chi_{K,M}$.

\begin{lemma}[Explicit two-sided Littlewood bounds for entire real Artin $L$-functions]\label{lem:littlewood}
Let $L/\mathbb{Q}$ be a finite Galois extension with Galois group $G$, and let $\chi = \sum_{\rho \neq \mathbf{1}} m_\rho \chi_\rho$ ($m_\rho \in \mathbb{Z}_{\ge 0}$) be any nonzero real-valued character of $G$ with $\langle \chi, \mathbf{1} \rangle_G = 0$, degree $D = \chi(1) \ge 1$, and Artin conductor $A = A(\chi) \in \mathbb{Z}_{\ge 1}$. Put $L(s, \chi) = \prod_{\rho \neq \mathbf{1}} L(s, \rho)^{m_\rho}$. Then $L(1, \chi) > 0$ and
\[
\Bigl(81 \log\bigl(\log A + 2D + 3\bigr)\Bigr)^{-D} \;\le\; L(1, \chi) \;\le\; \Bigl(81 \log\bigl(\log A + 2D + 3\bigr)\Bigr)^{D}.
\]
\end{lemma}

The proof of Lemma~\ref{lem:littlewood}, combining the Hadamard product for $\Lambda(s, \chi)$ under Proposition~\ref{prop:artin-grh} with an integrated smooth Mellin explicit formula, is completely self-contained and is given in Appendix~\ref{app:littlewood}.

\subsection{Proof of Theorem~\ref{thm:C} and the single-field residue corollary}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Given number fields $K, M \subset \overline{\mathbb{Q}}$ with $K \not\subseteq M$ and $M \not\subseteq K$, Lemma~\ref{lem:grassmann} ensures that $\chi_{K,M}$ is a nonzero genuine real-valued character with no trivial constituent, degree $D_{K,M} \ge 1$, global Artin conductor $A(K, M) = \frac{|\Delta_{KM}||\Delta_{K \cap M}|}{|\Delta_K||\Delta_M|} \in \mathbb{Z}_{\ge 1}$, and $L(1, \chi_{K,M}) = g(1) = \frac{\kappa_{KM}\kappa_{K \cap M}}{\kappa_K \kappa_M}$. Applying Lemma~\ref{lem:littlewood} to $\chi = \chi_{K,M}$ directly yields the two-sided bound
\[
B_{K,M}^{-D_{K,M}} \;\le\; \frac{\kappa_{KM}\,\kappa_{K \cap M}}{\kappa_K\,\kappa_M} \;\le\; B_{K,M}^{D_{K,M}},
\qquad B_{K,M} \;:=\; 81 \log\bigl(\log A(K, M) + 2D_{K,M} + 3\bigr).
\]
Applying the Analytic Class Number Formula $\kappa_F = 2^{r_1(F)}(2\pi)^{r_2(F)} h_F R_F / (w_F \sqrt{|\Delta_F|})$ to each of the four fields $F \in \{K, M, KM, K \cap M\}$ gives
\[
\frac{h_{KM} R_{KM} \cdot h_{K \cap M} R_{K \cap M}}{h_K R_K \cdot h_M R_M} \;=\; 2^{-\Delta r_1}(2\pi)^{-\Delta r_2}\,\frac{w_{KM}\,w_{K \cap M}}{w_K\,w_M}\,\sqrt{A(K, M)}\cdot g(1),
\]
where $\Delta r_i := r_i(KM) + r_i(K \cap M) - r_i(K) - r_i(M)$ ($i = 1, 2$), completing the proof.
\end{proof}

As an immediate self-contained corollary of Lemma~\ref{lem:littlewood} for direct use in the proof of Theorem~\ref{thm:B}, we record the corresponding bound for a single Dedekind zeta residue.

\begin{corollary}[Self-contained single-field residue bound]\label{cor:single-kappa}
For every number field $K$ of degree $d \ge 2$,
\[
\Bigl(81 \log\bigl(\log|\Delta_K| + 2d + 1\bigr)\Bigr)^{-(d-1)} \;\le\; \kappa_K \;\le\; \Bigl(81 \log\bigl(\log|\Delta_K| + 2d + 1\bigr)\Bigr)^{d-1}.
\]
\end{corollary}

\begin{proof}
Let $L/\mathbb{Q}$ be the Galois closure of $K/\mathbb{Q}$, $G = \operatorname{Gal}(L/\mathbb{Q})$, $H_K = \operatorname{Gal}(L/K)$, and $\chi_K := \operatorname{Ind}_{H_K}^G(\mathbf{1}) - \mathbf{1}$. By Frobenius reciprocity, $\langle \chi_K, \mathbf{1} \rangle_G = 1 - 1 = 0$ and $\langle \chi_K, \chi_\rho \rangle_G = \dim_{\mathbb{C}} V^{H_K} \ge 0$ for every $\rho \neq \mathbf{1}$. Hence $\chi_K$ is a genuine real-valued character of degree $D = d - 1 \ge 1$ and Artin conductor $A(\chi_K) = |\Delta_K|$, with $L(s, \chi_K) = \zeta_K(s)/\zeta(s)$ entire by Theorem~\ref{thm:alpoge}\textup{(3)(a)} and $L(1, \chi_K) = \kappa_K$. Applying Lemma~\ref{lem:littlewood} (with $2D + 3 = 2d + 1$) yields the corollary.
\end{proof}

We emphasize again that for individual residues $\kappa_K$, Garcia, Greni\'e, Lee, and Molteni~\cite[Thm.~1]{GGLM26} establish explicit two-sided bounds from the Extended Riemann Hypothesis alone whose lower bound has order $(\log\log|\Delta_K|)^{-1}$ (strictly stronger than $(\log\log|\Delta_K|)^{-(d-1)}$ for $d > 2$; see also~\cite{GL22,CLZ25}). Corollary~\ref{cor:single-kappa} is included purely so that Theorem~\ref{thm:B} below is completely self-contained.

\subsection{Proof of Theorem~\ref{thm:D}}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Fix an embedding $K \hookrightarrow \overline{\mathbb{Q}}$ so that $K^{\mathrm{un}} \subset \overline{\mathbb{Q}}$. Every continuous homomorphism $\varphi : \operatorname{Gal}(K^{\mathrm{un}}/K) \to H$ has finite image $H_0 = \operatorname{im}(\varphi) \le H$ of order $m_0 := |H_0| \mid m$, and $\ker(\varphi)$ fixes a unique intermediate field $L := (K^{\mathrm{un}})^{\ker(\varphi)} \subset \overline{\mathbb{Q}}$ containing $K$. Since $L/K$ is unramified at all finite places of $K$, the discriminant tower formula gives
\[
[L : \mathbb{Q}] \;=\; d m_0 \qquad \text{and} \qquad |\Delta_L| \;=\; |\Delta_K|^{m_0}.
\]
Moreover, $\varphi$ is uniquely determined by the pair $(L, \bar{\varphi})$, where $\bar{\varphi} : \operatorname{Gal}(L/K) \hookrightarrow H$ is an injective homomorphism. Any finite group of order $m_0 \ge 1$ is generated by at most $\lfloor \log_2 m_0 \rfloor$ elements (selecting generators greedily multiplies the subgroup order by at least $2$ at each step; for $m_0 = 1$ the empty set generates the trivial group), so for each fixed $L$ there are at most $m^{\lfloor \log_2 m_0 \rfloor}$ homomorphisms $\operatorname{Gal}(L/K) \to H$.

For each divisor $m_0 \mid m$, applying the discriminant-multiplicity bound of Theorem~\ref{thm:alpoge}\textup{(4)(b)} with degree $d m_0$, discriminant $D = |\Delta_K|^{m_0} \ge 1$, and parameter $q_0 := \lceil m / \varepsilon \rceil$ gives
\begin{align*}
\#\bigl\{L \subset \overline{\mathbb{Q}} : [L:\mathbb{Q}] = d m_0,\; |\Delta_L| = |\Delta_K|^{m_0}\bigr\}
\;&\le\; C_5(d m_0, q_0)\,\bigl(|\Delta_K|^{m_0}\bigr)^{\frac{1}{q_0 + 1}} \\
&\le\; C_5\bigl(d m_0, \lceil m/\varepsilon \rceil\bigr)\,|\Delta_K|^{\varepsilon},
\end{align*}
since $\frac{m_0}{q_0 + 1} \le \frac{m}{m/\varepsilon + 1} < \varepsilon$. Summing over all divisors $m_0 \mid m$ yields
\[
\bigl|\operatorname{Hom}_{\mathrm{cont}}\!\bigl(\operatorname{Gal}(K^{\mathrm{un}}/K), H\bigr)\bigr| \;\le\; C_{\mathrm{unr}}(d, H, \varepsilon)\,|\Delta_K|^{\varepsilon},
\]
with $C_{\mathrm{unr}}(d, H, \varepsilon) := \sum_{m_0 \mid m} m^{\lfloor \log_2 m_0 \rfloor}\, C_5(d m_0, \lceil m/\varepsilon \rceil)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
(1) For $d = 1$ ($K = \mathbb{Q}$), we have $|\Delta_{\mathbb{Q}}| = R_{\mathbb{Q}} = 1$, so the claim holds trivially with $c(1, e, \varepsilon) = 1$. Assume now that $d \ge 2$ and $e_K = \exp(\operatorname{Cl}(\mathcal{O}_K)) \le e$. Then $\operatorname{Cl}(\mathcal{O}_K) = \operatorname{Cl}(\mathcal{O}_K)[e_K]$, so the class-group torsion bound of Theorem~\ref{thm:alpoge}\textup{(4)(a)} with $q := \lceil 2/\varepsilon \rceil$ (ensuring $\frac{1}{q+1} < \frac{\varepsilon}{2}$) together with the monotonicity of $C_5(\cdot, q)$ yields
\[
h_K \;=\; \bigl|\operatorname{Cl}(\mathcal{O}_K)[e_K]\bigr| \;\le\; C_5\bigl((d+1)e_K, q\bigr)\,|\Delta_K|^{\frac{1}{q+1}} \;\le\; C_5\bigl((d+1)e, q\bigr)\,|\Delta_K|^{\frac{\varepsilon}{2}}.
\]
On the other hand, in the Analytic Class Number Formula $h_K R_K = \frac{w_K \sqrt{|\Delta_K|}}{2^{r_1}(2\pi)^{r_2}}\,\kappa_K$, we have $w_K \ge 2$ and $2^{r_1}(2\pi)^{r_2} = 2^{r_1}(\sqrt{2\pi})^{2r_2} \le (2\pi)^{d/2}$ (since $2 < \sqrt{2\pi}$ and $r_1 + 2r_2 = d$). Combining this with Corollary~\ref{cor:single-kappa} (or~\cite[Thm.~1]{GGLM26}) gives
\begin{equation}\label{eq:reg-lower-raw}
R_K \;\ge\; \frac{2}{(2\pi)^{d/2}\, C_5\bigl((d+1)e, \lceil 2/\varepsilon \rceil\bigr)} \cdot \frac{|\Delta_K|^{\frac{1}{2} - \frac{\varepsilon}{2}}}{\bigl(81 \log(\log|\Delta_K| + 2d + 1)\bigr)^{d-1}}.
\end{equation}
Since
\[
M(d, \varepsilon) \;:=\; \sup_{X \ge 1} X^{-\varepsilon/2}\,\Bigl(81 \log\bigl(\log X + 2d + 1\bigr)\Bigr)^{d-1} \;<\; \infty
\]
is an explicit elementary constant (bounding $\log u \le u^\eta/\eta$ twice), setting
\[
c(d, e, \varepsilon) \;:=\; \frac{2}{(2\pi)^{d/2}\, C_5\bigl((d+1)e, \lceil 2/\varepsilon \rceil\bigr)\, M(d, \varepsilon)}
\]
proves part~(1).

(2) Applying part~(1) with $\varepsilon = \delta/2$ yields $c(d, e, \delta/2)\,|\Delta_K|^{\frac{1}{2} - \frac{\delta}{2}} \le R_K \le R_0\,|\Delta_K|^{\frac{1}{2} - \delta}$, whence
\[
|\Delta_K| \;\le\; \left(\frac{R_0}{c(d, e, \delta/2)}\right)^{2/\delta}.
\]
The nearly linear field-counting bound of Theorem~\ref{thm:alpoge}\textup{(4)(c)} therefore gives an explicit upper bound on the number of such fields. In particular, let $K$ be any CM field of degree $2n$ (Galois or non-Galois) with maximal totally real subfield $K^+$ of degree $n$. By unit-index theory~\cite[Prop.~4.16]{Was97}, $R_K = 2^{n-1} Q_K^{-1} R_{K^+} \le 2^{n-1} R_{K^+}$ (where $Q_K = [\mathcal{O}_K^\times : \mu(K)\mathcal{O}_{K^+}^\times] \in \{1, 2\}$), while the discriminant tower formula gives $|\Delta_K| = |\Delta_{K^+}|^2 N_{K^+/\mathbb{Q}}(\mathfrak{d}_{K/K^+}) \ge |\Delta_{K^+}|^2$. For $n = 1$, $R_K = R_{\mathbb{Q}} = 1 \le |\Delta_K|^{1/4}$. For $n \ge 2$, the Analytic Class Number Formula and Corollary~\ref{cor:single-kappa} applied to $K^+$ (noting $r_1(K^+) = n$, $r_2(K^+) = 0$, $w_{K^+} = 2$, and $|\Delta_{K^+}| \le |\Delta_K|^{1/2} \le |\Delta_K|$) give
\[
R_{K^+} \;\le\; h_{K^+} R_{K^+} \;=\; \frac{2\sqrt{|\Delta_{K^+}|}}{2^n}\,\kappa_{K^+} \;\le\; 2^{1-n}\,|\Delta_K|^{1/4}\,\Bigl(81 \log\bigl(\log|\Delta_K| + 2n + 1\bigr)\Bigr)^{n-1},
\]
and hence $R_K \le |\Delta_K|^{1/4}\bigl(81 \log(\log|\Delta_K| + 2n + 1)\bigr)^{n-1} \le R_0(n, \eta)\,|\Delta_K|^{\frac{1}{4} + \eta}$ for every $\eta \in (0, \tfrac{1}{4})$. Effective finiteness of CM fields of degree $2n$ with $e_K \le e$ follows immediately from part~(2) with $\delta = \tfrac{1}{4} - \eta$.

(3) Write $\log^{(m)}$ and $\log_2^{(m)}$ for the $m$-fold iterated natural and base-$2$ logarithms, respectively, and $\exp^{\circ m}$ for the $m$-fold iterated exponential. Let $d \ge 2$, $a := \delta/2 \in (0, \tfrac{1}{4})$, $q := \lceil 4/\delta \rceil$, and $b := 6\log_2(q + 1) \ge 6$. Taking $e = e_K$ and $\varepsilon = a = \delta/2$ in part~(1) (combining~\eqref{eq:reg-lower-raw} with $M(d, \delta/2)$) and comparing with $R_K \le R_0 |\Delta_K|^{\frac{1}{2} - \delta}$ gives
\[
C_5\bigl((d+1)e_K, q\bigr) \;\ge\; c_0\,|\Delta_K|^{a}, \qquad c_0 \;:=\; c_0(d, R_0, \delta) \;=\; \frac{2}{(2\pi)^{d/2}\, M(d, \delta/2)\, R_0}.
\]
Set the explicit threshold
\[
D_0(d, R_0, \delta) \;:=\; \max\!\left(\exp\!\left(\frac{2|\log c_0|}{a}\right),\; \exp\!\left(\frac{4}{a^2}\right),\; \exp^{\circ 6}(4b + 4)\right),
\]
and suppose $X := |\Delta_K| \ge D_0(d, R_0, \delta)$. Write $X_1 := c_0 X^a$. Since $\frac{a}{2}\log X \ge |\log c_0|$, we have $X_1 = X^{a/2}(c_0 X^{a/2}) \ge X^{a/2}$. Since $\log X \ge 4/a^2$, it follows that $\log X_1 \ge \frac{a}{2}\log X \ge (\log X)^{1/2}$, and taking logarithms gives $\log^{(2)} X_1 \ge \frac{1}{2}\log^{(2)} X$. Because $\log^{(6)} X \ge 4b + 4 \ge 28 > 4$, we have $\log^{(k)} X \ge 4$ for every $k \in \{2, 3, 4, 5, 6\}$. Since $u \ge 4$ implies $\log(u/2) = \log u - \log 2 \ge \frac{1}{2}\log u$, applying $\log$ three times in succession gives $\log^{(5)} X_1 \ge \frac{1}{2}\log^{(5)} X \ge 2 > 1$, and one further logarithm yields
\[
\log^{(6)} X_1 \;\ge\; \log^{(6)} X - \log 2 \;\ge\; \frac{3}{4}\,\log^{(6)} X
\]
(as $\log^{(6)} X \ge 4 > 4\log 2$). In particular, $\log^{(k)} X_1 > 1$ for every $0 \le k \le 6$, so $\log_2 u > \log u$ ($u > 1$) implies by induction that $\log_2^{(6)} X_1 > \log^{(6)} X_1 \ge \frac{3}{4}\log^{(6)} X$. Recalling $C_5(N, q) = \operatorname{tower}\bigl(5,\, 2^{7(N+4)^4}(q+1)^6\bigr)$, taking six successive base-$2$ logarithms and subtracting $b = 6\log_2(q + 1) \le \frac{1}{4}\log^{(6)} X$ yields
\[
7\bigl((d+1)e_K + 4\bigr)^4 \;\ge\; \log_2^{(6)}(X_1) - b \;>\; \frac{1}{2}\,\log^{(6)}|\Delta_K|.
\]
Dividing by $7$, taking fourth roots, subtracting $4$, and dividing by $d + 1$ gives
\[
e_K \;\ge\; c'(d, \delta)\,\bigl(\log^{(6)}|\Delta_K|\bigr)^{1/4} - \frac{4}{d + 1}
\]
with $c'(d, \delta) := (d + 1)^{-1} 14^{-1/4}$ for all $|\Delta_K| \ge D_0(d, R_0, \delta)$, proving $e_K \to \infty$ effectively.
\end{proof}

\begin{remark}[Non-CM applicability example: Richaud--Degert real quadratic fields]\label{rem:rd-fields}
Theorem~\ref{thm:B} applies across all degrees $d \ge 1$ and arbitrary signatures, without assuming normality or the CM property (compare Silverman's general bound $R_K \gg_d (\log|\Delta_K|)^{r - \rho}$, where $r$ is the unit rank of $K$ and $\rho = \max_{F \subsetneq K} r(F)$ is the maximal unit rank of a proper subfield~\cite{Sil84}, alongside Friedman's absolute lower bounds~\cite{Fri89}). As a concrete non-CM illustration, for every positive integer $m$ such that $D = m^2 + 1$ is squarefree (an infinite family by Estermann~\cite{Est31}), the real quadratic field $K = \mathbb{Q}(\sqrt{m^2+1})$ is non-CM with $|\Delta_K| \ge m^2 + 1 > m^2$ and nontrivial unit $u = m + \sqrt{m^2+1} \in \mathcal{O}_K^\times$ of norm $-1$. Its regulator therefore satisfies
\[
R_K \;\le\; \log\bigl(m + \sqrt{m^2+1}\bigr) \;<\; \frac{1}{2}\log|\Delta_K| + \log 2,
\]
placing $K$ inside the small-regulator regime $R_K \le R_0 |\Delta_K|^{\frac{1}{2} - \delta}$ for every $\delta \in (0, \tfrac{1}{2})$, so Theorem~\ref{thm:B}(3) applies directly to give $e_K \to \infty$ effectively. For this $d = 2$ family, however, every primitive integer solution $(a, b)$ to $0 < |a^2 - (m^2 + 1)b^2| < \sqrt{m^2 + 1}$ arises from a convergent of the period-$1$ continued fraction $\sqrt{m^2 + 1} = [m; \overline{2m}]$, all of which have norm $\pm 1$; consequently every non-unit primitive principal ideal of $\mathcal{O}_K$ has norm at least $\sqrt{m^2 + 1}$ when $m$ is odd (where $\mathcal{O}_K = \mathbb{Z}[\sqrt{m^2 + 1}]$) and at least $\tfrac{1}{4}\sqrt{m^2 + 1}$ when $m$ is even (where $\mathcal{O}_K = \mathbb{Z}[\frac{1+\sqrt{m^2+1}}{2}]$, dividing by $4$). Thus an ERH small split prime $p \ll (\log|\Delta_K|)^2$ already yields the stronger lower bound $e_K \gg \log|\Delta_K|/\log\log|\Delta_K|$ by the Boyd--Kisilevsky and Weinberger mechanism~\cite{BK72,Wei73,Bha26}. The distinctive reach of Theorem~\ref{thm:B} lies rather in its uniformity across arbitrary degrees $d \ge 2$ and arbitrary signatures without normality or CM hypotheses, where no continued-fraction norm barrier is available.
\end{remark}
\section{Discussion}\label{sec:discussion}

We conclude by recording the main structural limitations of Theorems~\ref{thm:A}--\ref{thm:D} and several natural directions for refinement.

\medskip\noindent\textbf{Tower constants and effective rates.}
Every result in this paper that invokes class-group $\ell$-torsion or discriminant-multiplicity bounds from Theorem~\ref{thm:alpoge}\textup{(4)} inherits the five-exponential constant $C_5(N, q)$ of~\eqref{eq:C5-def}. In Theorem~\ref{thm:A}, this enters $C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)$ alongside the primorial cutoff $T = \lceil \ell^{4g d M_{\max}/\varepsilon} \rceil$; in Theorem~\ref{thm:B}(3), inverting $C_5((d+1)e_K, \lceil 4/\delta \rceil)$ produces the six-fold iterated logarithm $(\log^{(6)}|\Delta_K|)^{1/4}$. By contrast, Theorem~\ref{thm:C} (and Lemma~\ref{lem:littlewood}) uses only ERH, Artin holomorphy, and Dedekind compositum holomorphy, yielding the elementary constant~$81$ with no exponential tower. Any quantitative improvement in the implied constant of the $\ell$-torsion conjecture---for instance, from a five-exponential tower to a single-exponential or polynomial dependence on $(d, \ell, 1/\varepsilon)$---would transfer mechanically through our proofs to sharpen both $C_{\mathrm{Sel}}(d, g, \ell, \varepsilon)$ and the lower bound on $e_K$ in Theorem~\ref{thm:B}(3).

\medskip\noindent\textbf{Algebraic versus analytic rank bounds.}
Theorem~\ref{thm:A}(2) establishes the purely algebraic bound $\operatorname{rank} A(K) = o_{d, g}(\log(|\Delta_K|\operatorname{rad}(N_A) + 2))$, using only class-group $2$-torsion in $L = K(A[2])$ and avoiding BSD, automorphy, and Hasse--Weil GRH for $L(A, s)$. On the analytic side, Mestre's explicit-formula method~\cite{Mes86} achieves the stronger rate $\operatorname{rank} E(\mathbb{Q}) \ll \log N_E / \log\log N_E$ for elliptic curves assuming BSD, modularity, and GRH for $L(E, s)$. Closing the gap between purely algebraic $o_{d, g}(\log(|\Delta_K|\operatorname{rad}(N_A) + 2))$ and an explicit algebraic saving such as $O_{K, g}(\log(\operatorname{rad}(N_A) + 3) / \log\log(\operatorname{rad}(N_A) + 3))$ at fixed~$K$ (or with $|\Delta_K|\operatorname{rad}(N_A) + 3$ as $K$ varies) remains open: even an optimal class-group torsion bound $|\mathrm{Cl}(\mathcal{O}_L)[2]| \ll_{d,g,\varepsilon} |\Delta_L|^\varepsilon$ still faces the $S_L$-unit contribution $2^{2g d M \omega(N_A)}$, where $\omega(N_A) \le (1 + o(1)) \log(\operatorname{rad}(N_A) + 3) / \log\log(\operatorname{rad}(N_A) + 3)$ is tight on primorial conductors. Consequently, improving the algebraic rank bound below $\log(\operatorname{rad}(N_A) + 3)/\log\log(\operatorname{rad}(N_A) + 3)$ requires local Selmer cancellation inside $H^1(G_{K, S}, A[2])$, not merely sharper bounds on $\mathrm{Cl}(\mathcal{O}_L)[2]$.

\medskip\noindent\textbf{Uniformity in dimension and sharper regulator bounds.}
Remark~\ref{rem:sharpness-dim} shows that $g = \dim A$ cannot be removed from Theorem~\ref{thm:A}, because $A_p = E^p \times E^{(p)}$ satisfies $\operatorname{rank} A_p(\mathbb{Q}) \ge \operatorname{rad}(N_{A_p})/37$. It is natural to ask whether a uniform bound of the shape $\operatorname{rank} A(K) = o_d(g \log(|\Delta_K|\operatorname{rad}(N_A) + 2))$ holds for \emph{simple} abelian varieties $A/K$ of growing dimension $g$, where repeated isogeny factors like $E^p$ are excluded. Similarly, for Theorem~\ref{thm:B}, determining whether non-CM small-regulator families of degree $d \ge 3$ satisfy polynomial-in-$\log|\Delta_K|$ lower bounds on $e_K$---matching the imaginary-quadratic and Richaud--Degert scale $\log|\Delta_K|/\log\log|\Delta_K|$---remains an inviting open problem.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix
\section{Self-contained proof of Lemma~\ref{lem:littlewood}}\label{app:littlewood}

We prove the explicit two-sided Littlewood bound of Lemma~\ref{lem:littlewood} completely from scratch, using only Proposition~\ref{prop:artin-grh}, Brauer induction~\cite{Bra47}, standard Hadamard factorization~\cite[Prop.~5.7]{IK04}, and the explicit Mertens bound of Rosser and Schoenfeld~\cite[eq.~(3.20)]{RS62}.

\begin{proof}[Proof of Lemma~\ref{lem:littlewood}]
By Proposition~\ref{prop:artin-grh}, every irreducible factor $L(s, \rho)$ ($\rho \neq \mathbf{1}$) is entire, nonzero at $s = 1$, and has all its zeros in $\{\operatorname{Re}(s) > 0\}$ on the critical line $\operatorname{Re}(s) = \tfrac{1}{2}$. Hence $L(s, \chi) = \prod_{\rho \neq \mathbf{1}} L(s, \rho)^{m_\rho}$ is entire of order $1$, real-valued on $\mathbb{R}$, strictly positive on $[1, \infty)$ (since $L(\sigma, \chi) \to 1$ as $\sigma \to +\infty$ and $L(\sigma, \chi) \neq 0$ for $\sigma > \tfrac{1}{2}$), and all its nontrivial zeros $\gamma = \tfrac{1}{2} + i t_\gamma$ ($t_\gamma \in \mathbb{R}$) lie on $\operatorname{Re}(s) = \tfrac{1}{2}$.

\medskip
\noindent\textbf{Step 1 (Explicit zero-sum bound via the Hadamard product).}
Let $V_\chi$ afford $\chi$, let $c \in G$ be a complex conjugation, and set $a_+ := \dim_{\mathbb{C}} V_\chi^{c = +1} \ge 0$ and $a_- := \dim_{\mathbb{C}} V_\chi^{c = -1} \ge 0$, so that $a_+ + a_- = D$. The completed Artin $L$-function
\[
\Lambda(s, \chi) \;:=\; A^{s/2}\,\pi^{-D s/2 - a_-/2}\,\Gamma\!\left(\frac{s}{2}\right)^{a_+}\Gamma\!\left(\frac{s+1}{2}\right)^{a_-} L(s, \chi)
\]
is entire of order $1$ (since $L(s, \chi)$ is entire and $\chi$ contains no trivial constituent, the gamma poles at $s = -2k$ of order $a_+$ and $s = -2k - 1$ of order $a_-$ for $k \in \mathbb{Z}_{\ge 0}$ are cancelled by the trivial zeros of $L(s, \chi)$) and satisfies the functional equation $\Lambda(s, \chi) = \varepsilon(\chi)\,\Lambda(1 - s, \chi)$ with $\varepsilon(\chi) \in \{\pm 1\}$ (by Brauer's induction theorem~\cite{Bra47} and Hecke's functional equation, since $\bar{\chi} = \chi$). By the Hadamard factorization $\Lambda(s, \chi) = e^{B_0 + B_1 s}\prod_\gamma (1 - s/\gamma)e^{s/\gamma}$ with $\operatorname{Re}(B_1) = -\sum_\gamma \operatorname{Re}(1/\gamma)$ (following from $|\Lambda(s, \chi)| = |\Lambda(1 - \bar{s}, \chi)|$; see~\cite[Prop.~5.7]{IK04}), taking the real part of the logarithmic derivative at $s = 2$ yields
\begin{equation}\label{eq:hadamard-s2}
\sum_\gamma \frac{3/2}{(3/2)^2 + t_\gamma^2} \;=\; \frac{1}{2}\log A - \frac{D}{2}\log\pi + \frac{a_+}{2}\frac{\Gamma'}{\Gamma}(1) + \frac{a_-}{2}\frac{\Gamma'}{\Gamma}\!\left(\frac{3}{2}\right) + \frac{L'}{L}(2, \chi).
\end{equation}
For $\operatorname{Re}(s) > 1$, write $-\frac{L'}{L}(s, \chi) = \sum_{n=2}^{\infty} \Lambda_\chi(n)\,n^{-s}$. At every rational prime $p$, the local Euler factor $\det(1 - p^{-s}\rho_\chi(\operatorname{Frob}_p)|_{V_\chi^{I_p}})^{-1}$ has at most $D$ eigenvalues, each of modulus $1$, so $|\Lambda_\chi(p^k)| \le D\log p$ for all prime powers $p^k$. Therefore
\[
\left|\frac{L'}{L}(2, \chi)\right| \;\le\; D\left(-\frac{\zeta'}{\zeta}(2)\right) \;<\; 0.57\,D.
\]
Using $\frac{\Gamma'}{\Gamma}(1) = -\gamma_{\mathrm{EM}} < 0$ (where $\gamma_{\mathrm{EM}} = 0.5772\ldots$ is the Euler--Mascheroni constant), $\frac{\Gamma'}{\Gamma}(\tfrac{3}{2}) = 2 - \gamma_{\mathrm{EM}} - 2\log 2 < 0.04$, and $-\tfrac{1}{2}\log\pi < -0.57$, the coefficient of $D$ on the right-hand side of~\eqref{eq:hadamard-s2} is at most $-0.57 + 0.02 + 0.57 = 0.02 < 1$, whence
\[
\sum_\gamma \frac{3/2}{(3/2)^2 + t_\gamma^2} \;\le\; \frac{1}{2}\log A + D.
\]
Since $\frac{1}{1/4 + t^2} \le 9\cdot\frac{1}{9/4 + t^2} = 6\cdot\frac{3/2}{(3/2)^2 + t^2}$ for every $t \in \mathbb{R}$, it follows that
\begin{equation}\label{eq:zero-sum}
\sum_\gamma \frac{1}{\tfrac{1}{4} + t_\gamma^2} \;\le\; 3\log A + 6D.
\end{equation}

\medskip
\noindent\textbf{Step 2 (Smooth Mellin explicit formula integrated on $[1, \infty)$).}
Set $x := (\log A + 2D + 3)^2 \ge 25$, and define the piecewise-linear weight
\[
w_x(n) \;:=\; \begin{cases}
1, & 1 \le n \le x, \\
\dfrac{\log(x^2/n)}{\log x}, & x < n \le x^2, \\
0, & n > x^2.
\end{cases}
\]
Its Mellin transform
\[
M_x(u) \;:=\; \frac{x^{2u} - x^u}{u^2 \log x}
\]
is meromorphic on $\mathbb{C}$ with a single simple pole at $u = 0$ of residue $1$, satisfies $\frac{1}{2\pi i}\int_{(2)} M_x(u)\,y^{-u}\,du = w_x(y)$ for all $y > 0$, and decays as $O(|u|^{-2})$ on vertical lines. For any real $\sigma \ge 1$, start from the vertical integral
\[
\sum_{n \le x^2} \frac{\Lambda_\chi(n)}{n^\sigma}\,w_x(n) \;=\; \frac{1}{2\pi i}\int_{(2)} -\frac{L'}{L}(\sigma + u, \chi)\,M_x(u)\,du.
\]
To shift the contour leftward, fix an integer $N \ge 1$ and set $R_N := 2N + \sigma + \tfrac{1}{2}$, so the vertical line $\operatorname{Re}(u) = -R_N$ avoids all trivial zeros $\rho_k \in \mathbb{Z}_{\le 0}$ by distance at least $\tfrac{1}{2}$. By the standard local zero-density bound $N(T + 1, \chi) - N(T, \chi) \ll \log A + D\log(T + 2)$ (obtained by shifting~\eqref{eq:hadamard-s2} to $s = 2 + iT$; cf.~\cite[Ch.~5]{IK04}), each unit interval $[m, m + 1]$ ($m \in \mathbb{Z}_{\ge 2}$) contains an admissible ordinate $T_m$ at distance $\gg (\log A + D\log(m + 2))^{-1}$ from every zero ordinate $t_\gamma$, along which $|\frac{L'}{L}(\sigma + u, \chi)| \ll_{R_N} (\log A + D\log(m + 2))^2$ uniformly for $-R_N \le \operatorname{Re}(u) \le 2$. On the horizontal segments $\operatorname{Im}(u) = \pm T_m$ of the rectangle with vertices $2 \pm i T_m$ and $-R_N \pm i T_m$, we have $|M_x(u)| \le \frac{2 x^{4}}{T_m^2 \log x}$, so at fixed $R_N$ the horizontal integrals are $O_{x, A, D, R_N}((\log T_m)^2 / T_m^2) \to 0$ as $m \to \infty$. Letting $m \to \infty$ first (noting that $L(s, \chi)$ is entire, so there is no pole at $\sigma + u = 1$) shifts the contour to $\operatorname{Re}(u) = -R_N$ while collecting the absolutely convergent sum over all nontrivial zeros $\gamma$ and the finite sum over trivial zeros $\rho_k > \sigma - R_N$. On the left vertical line $\operatorname{Re}(u) = -R_N$, the functional equation and Stirling's formula give $|\frac{L'}{L}(\sigma + u, \chi)| \ll \log A + D\log(R_N + |t| + 2)$ while $|M_x(u)| \le \frac{2 x^{-R_N}}{(R_N^2 + t^2)\log x}$, so the left vertical integral vanishes exponentially as $N \to \infty$. Passing to the limit $N \to \infty$ yields the exact identity
\begin{equation}\label{eq:mellin-explicit}
-\frac{L'}{L}(\sigma, \chi) \;=\; \sum_{n \le x^2} \frac{\Lambda_\chi(n)}{n^\sigma}\,w_x(n) + \frac{1}{\log x}\sum_\gamma \frac{x^{2(\gamma - \sigma)} - x^{\gamma - \sigma}}{(\gamma - \sigma)^2} + \frac{1}{\log x}\sum_{\rho_k} \frac{x^{2(\rho_k - \sigma)} - x^{\rho_k - \sigma}}{(\rho_k - \sigma)^2},
\end{equation}
where $\rho_k$ ranges over the trivial zeros ($-2k$ with multiplicity $a_+$ and $-2k - 1$ with multiplicity $a_-$, $k \ge 0$).

Integrate~\eqref{eq:mellin-explicit} over $\sigma \in [1, \infty)$. Since $L(\sigma, \chi) > 0$ on $[1, \infty)$ and $L(\sigma, \chi) \to 1$ as $\sigma \to +\infty$, the left-hand side integrates to $\int_1^\infty -\frac{L'}{L}(\sigma, \chi)\,d\sigma = \log L(1, \chi)$. On the right-hand side, all three series converge uniformly and absolutely after term-by-term integration, and we bound each in turn:
\begin{enumerate}
\item \emph{Prime-power sum.} Using $|\Lambda_\chi(p^k)| \le D\log p$, $\int_1^\infty p^{-k\sigma}\,d\sigma = (k p^k \log p)^{-1}$, and $0 \le w_x(n) \le 1$,
\[
\left|\sum_{n \le x^2} \frac{\Lambda_\chi(n)}{n\log n}\,w_x(n)\right| \;\le\; D\sum_{p \le x^2} \frac{1}{p} + D\sum_p \sum_{k \ge 2} \frac{1}{k p^k}.
\]
The prime-power tail satisfies $\sum_p \sum_{k \ge 2} \frac{1}{k p^k} \le \frac{1}{2}\sum_{n \ge 2} \frac{1}{n(n-1)} = \frac{1}{2}$. For $Y := x^2 \ge 625$, Rosser and Schoenfeld~\cite[eq.~(3.20)]{RS62} give
\[
\sum_{p \le Y} \frac{1}{p} \;<\; \log\log Y + B + \frac{1}{(\log Y)^2} \;<\; \log\log Y + 0.29 \;<\; \log\log(x^2) + 1
\]
(where $B = 0.26149\ldots$ is Mertens's constant). Thus the prime-power sum is bounded in absolute value by $D(\log\log(x^2) + \tfrac{3}{2})$.

\item \emph{Nontrivial-zero sum.} For every $\gamma = \tfrac{1}{2} + i t_\gamma$ and $\sigma \ge 1$, we have $|\gamma - \sigma|^2 \ge \tfrac{1}{4} + t_\gamma^2$, so
\[
\left|\int_1^\infty \frac{x^{2(\gamma - \sigma)} - x^{\gamma - \sigma}}{(\gamma - \sigma)^2}\,d\sigma\right| \;\le\; \frac{1}{\tfrac{1}{4} + t_\gamma^2}\int_1^\infty \bigl(x^{1 - 2\sigma} + x^{\frac{1}{2} - \sigma}\bigr)\,d\sigma \;=\; \frac{\tfrac{1}{2}x^{-1} + x^{-1/2}}{\bigl(\tfrac{1}{4} + t_\gamma^2\bigr)\log x}.
\]
Summing over $\gamma$ and applying~\eqref{eq:zero-sum} (with $x^{1/2} = \log A + 2D + 3 \ge 5$ and $\log x \ge \log 25 > 3.21$) yields
\[
\left|\frac{1}{\log x}\sum_\gamma \int_1^\infty \frac{x^{2(\gamma - \sigma)} - x^{\gamma - \sigma}}{(\gamma - \sigma)^2}\,d\sigma\right| \;\le\; \frac{\tfrac{3}{2}x^{-1/2}}{(\log x)^2}\,(3\log A + 6D) \;\le\; \frac{9}{2(\log 25)^2} \;<\; 0.44 \;<\; \frac{1}{2}.
\]

\item \emph{Trivial-zero sum.} For each trivial zero $\rho_k \le 0$ and $\sigma \ge 1$, we have $|\rho_k - \sigma| \ge 1 + |\rho_k|$, whence
\[
\left|\int_1^\infty \frac{x^{2(\rho_k - \sigma)} - x^{\rho_k - \sigma}}{(\rho_k - \sigma)^2}\,d\sigma\right| \;\le\; \frac{\tfrac{1}{2}x^{-2} + x^{-1}}{(1 + |\rho_k|)^2 \log x} \;\le\; \frac{\tfrac{3}{2}x^{-1}}{(1 + |\rho_k|)^2 \log x}.
\]
Since $\sum_{k=0}^\infty (1 + 2k)^{-2} = \pi^2/8 < \tfrac{5}{4}$ and $\sum_{k=0}^\infty (2 + 2k)^{-2} = \pi^2/24 < \tfrac{1}{2}$ and $a_+ + a_- = D$, summing over all trivial zeros gives at most $\frac{15 D}{8 x (\log x)^2} < 0.01\,D$.
\end{enumerate}

Combining bounds~(1)--(3) with $\tfrac{1}{2} \le \tfrac{1}{2}D$ (as $D \ge 1$) and the identity
\[
\log\log(x^2) \;=\; \log\bigl(4\log(\log A + 2D + 3)\bigr),
\]
we obtain
\[
\bigl|\log L(1, \chi)\bigr| \;\le\; D\Bigl(\log\log(x^2) + \frac{3}{2} + \frac{1}{2} + 0.01\Bigr) \;<\; D\Bigl(\log\bigl(4\log(\log A + 2D + 3)\bigr) + 3\Bigr).
\]
Since $4 e^3 = 80.342\ldots < 81$, exponentiating yields the stated two-sided inequality.
\end{proof}

\section{Proofs of the wild-ramification and primorial lemmas}\label{app:selmer-lemmas}

We record here the complete, self-contained proofs of Lemmas~\ref{lem:wild-disc} and~\ref{lem:primorial} used in Section~\ref{sec:selmer}.

\begin{proof}[Proof of Lemma~\ref{lem:wild-disc}]
(1) As an abstract abelian group, $A[\ell](\overline{K}) \cong (\bZ/\ell\bZ)^{2g}$, so the Galois action on $\ell$-torsion defines an injective homomorphism $\Gal(K(A[\ell])/K) \hookrightarrow \operatorname{GL}_{2g}(\bZ/\ell\bZ)$, a group of order strictly less than $\ell^{4g^2}$. Adjoining a primitive $\ell$-th root of unity $\zeta_\ell$ increases the extension degree by a factor at most $\varphi(\ell) \le \ell$, giving $M = [L : K] \le |\operatorname{GL}_{2g}(\bZ/\ell\bZ)| \cdot \varphi(\ell) \le \ell^{4g^2 + 1}$ and $\mu_\ell \subset L^\times$ without any polarization hypothesis on $A$. For every finite place $v \notin S_{\mathrm{bad}}(A) \cup S_\ell$, we have $v \nmid \ell$ and $A$ has good reduction at $v$; by the N\'eron--Ogg--Shafarevich criterion~\cite[Thm.~1]{ST68}, the inertia subgroup $I_v$ acts trivially on $A[\ell]$ (and trivially on $\mu_\ell$), so $v$ is unramified in $L/K$.

(2) Let $v$ be any finite place of $K$ lying above a rational prime $p$, and let $w \mid v$ be a place of $L$ with ramification index $e_w := e(L_w/K_v)$ and inertia degree $f_w := f(L_w/K_v)$. Let $E_0$ be the maximal unramified subextension of $L_w/K_v$. Then $L_w/E_0$ is totally ramified of degree $e_w$, so $\cO_{L_w} = \cO_{E_0}[\pi_w]$ where a uniformizer $\pi_w$ of $L_w$ satisfies an Eisenstein polynomial
\[
P(x) \;=\; x^{e_w} + \sum_{j=0}^{e_w - 1} a_j x^j \in \cO_{E_0}[x] \qquad \bigl(v_{E_0}(a_j) \ge 1\text{ for all }0 \le j \le e_w - 1\bigr)
\]
(see Serre~\cite[Ch.~III, \S6, Prop.~12--13]{Ser79}). The relative different satisfies $\mathfrak{D}_{L_w/K_v} = \mathfrak{D}_{L_w/E_0} = (P'(\pi_w))$, where
\[
P'(\pi_w) \;=\; e_w \pi_w^{e_w - 1} + \sum_{j=1}^{e_w - 1} j a_j \pi_w^{j - 1}.
\]
Setting $a_{e_w} := 1$, the nonzero summands among $j a_j \pi_w^{j-1}$ ($1 \le j \le e_w$, which include the leading term $e_w \pi_w^{e_w - 1} \neq 0$) have $v_w$-valuations in pairwise distinct residue classes modulo $e_w$. By the strict ultrametric triangle inequality,
\[
v_w(\mathfrak{D}_{L_w/K_v}) \;=\; \min_{1 \le j \le e_w} v_w(j a_j \pi_w^{j-1}) \;\le\; v_w(e_w \pi_w^{e_w - 1}) \;=\; e_w - 1 + e_w\, v_{E_0}(e_w).
\]
Because $E_0/K_v$ is unramified, $v_{E_0}(e_w) = e(E_0/\bQ_p) v_p(e_w) = e(K_v/\bQ_p) v_p(e_w)$. Taking local norms from $L_w$ to $K_v$ and summing over all $w \mid v$ (using $\sum_{w \mid v} e_w f_w = M$ and $e_w \mid M$, so $v_p(e_w) \le v_p(M)$), we obtain:
\begin{itemize}
\item if $v \notin S_{\mathrm{fin}}$, then $e_w = 1$ for every $w \mid v$, so $v_v(\mathfrak{d}_{L/K}) = 0$;
\item if $v \in S_{\mathrm{fin}}$, then
\[
v_v(\mathfrak{d}_{L/K}) \;=\; \sum_{w \mid v} f_w\, v_w(\mathfrak{D}_{L_w/K_v}) \;\le\; M\bigl(1 + e(K_v/\bQ_p)\, v_p(M)\bigr).
\]
\end{itemize}
Now fix a rational prime $p \mid \ell\rad(N_A)$ and sum $f(K_v/\bQ_p)\, v_v(\mathfrak{d}_{L/K})$ over all $v \in S_{\mathrm{fin}}$ lying over $p$. Using $\sum_{v \mid p} f(K_v/\bQ_p) \le \sum_{v \mid p} e(K_v/\bQ_p) f(K_v/\bQ_p) = d$, we obtain
\[
v_p\!\bigl(N_{K/\bQ}(\mathfrak{d}_{L/K})\bigr) \;=\; \sum_{\substack{v \mid p \\ v \in S_{\mathrm{fin}}}} f(K_v/\bQ_p)\, v_v(\mathfrak{d}_{L/K}) \;\le\; dM + dM\, v_p(M).
\]
Multiplying over all rational primes $p \mid \ell\rad(N_A)$ and observing that $\prod_{p \mid M} p^{v_p(M)} = M$ while $\rad(\ell\rad(N_A)) \le \ell\rad(N_A)$, we find
\[
N_{K/\bQ}(\mathfrak{d}_{L/K}) \;\le\; \bigl(\rad(\ell N_A)\bigr)^{dM} \cdot M^{dM} \;\le\; (\ell M)^{dM} \cdot \bigl(\rad(N_A)\bigr)^{dM}.
\]
Substituting this estimate into the discriminant tower formula $|\Disc_L| = |\Disc_K|^M N_{K/\bQ}(\mathfrak{d}_{L/K})$ completes the proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:primorial}]
(1) For any finite abelian group $H$, the exact sequence
\[
0 \longrightarrow H[\ell] \longrightarrow H \xrightarrow{\;\cdot \ell\;} H \longrightarrow H/\ell H \longrightarrow 0
\]
implies $|H[\ell]| = |H/\ell H|$. A surjection $G \twoheadrightarrow B$ induces a surjection $G/\ell G \twoheadrightarrow B/\ell B$, whence $|B[\ell]| = |B/\ell B| \le |G/\ell G| = |G[\ell]|$.

(2) Write $R := \rad(n) = \prod_{p \mid n} p$. At most $T$ distinct prime divisors of $n$ satisfy $p \le T$, while every prime divisor $p > T$ contributes a factor strictly greater than $T$ to $R$; hence $\#\{p \mid n : p > T\} \le \frac{\log R}{\log T}$ and
\[
\omega(n) \;\le\; T + \frac{\log R}{\log T}.
\]
Because $T = \lceil \ell^{C/\eta} \rceil$ satisfies $\log T \ge \frac{C\log\ell}{\eta}$, we conclude that
\[
\ell^{C\,\omega(n)} \;\le\; \ell^{CT} \cdot \exp\!\left(C(\log\ell)\frac{\log R}{\log T}\right) \;\le\; \ell^{CT} \cdot R^{\eta}. \qedhere
\]
\end{proof}

\end{document}